\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{thmE}{Theorem E}
\newtheorem*{thmF}{Theorem F}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm m}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\B}{\mathrm{B}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\Hdg}{\mathrm{Hdg}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Or}{\mathrm{O}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\et}{\mathrm{\acute{e}t}}

\title[Algebraic relations among periods of K3 surfaces]{Algebraic relations among periods of K3 surfaces}
\author{Aryan Desai}
\date{December 13, 2026}

\begin{document}

\begin{abstract}
Let $X$ be a K3 surface over a number field. We prove that the comparison isomorphism between the algebraic de Rham cohomology and the rational Betti cohomology of $X$ is a generic point, over $\Qbar$, of the torsor of absolute Hodge periods. Consequently, the transcendence degree of the field generated by the periods of $X$ is the dimension of the Mumford--Tate group of $X$, which we compute in terms of the Picard number and the endomorphism field of the transcendental lattice; if $X$ has Picard number one and no real multiplication, it equals $211$. We give explicit generators for the ideal of all algebraic relations among the periods, determine the transcendence degree of the periods of the holomorphic $2$-form, and show that de Rham--Betti classes on all powers of $X$ are Hodge classes. We prove the analogous statements for the second cohomology of projective hyper-K\"ahler varieties, and in all degrees for hyper-K\"ahler varieties of known deformation type.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

\subsection{Periods}
Let $K\subset\C$ be a number field and let $X$ be a smooth projective variety over $K$. For every $k\geq 0$, Grothendieck's comparison theorem \cite{Gr66} provides an isomorphism
\[
\varpi_X\colon H^k_\dR(X/K)\otimes_K\C\xrightarrow{\ \sim\ } H^k(X(\C),\Q)\otimes_\Q\C .
\]
With respect to a $K$-basis $(\omega_j)$ of $H^k_\dR(X/K)$ and a $\Q$-basis of $H^k(X(\C),\Q)$ with dual basis $(\gamma_i)$ of $H_k(X(\C),\Q)$, the matrix of $\varpi_X$ is the period matrix $\Pi=(\int_{\gamma_i}\omega_j)_{i,j}$. Grothendieck conjectured \cite[p.~102, note (10)]{Gr66} that every polynomial relation with algebraic coefficients among the periods of $X$ comes from algebraic cycles on the powers of $X$. In the formulation of Andr\'e \cite[Ch.~7 and \S23]{An04} (see also \cite{BC16}), $\varpi_X$ is a complex point of a torsor under the motivic Galois group of $X$, the conjecture asserts that this point is generic over $\Qbar$, and in particular
\[
\trdeg_\Q\Qbar(\Pi)=\dim G_{\mathrm{mot}}(X).
\]
Very few cases are known. For elliptic curves with complex multiplication the statement is Chudnovsky's theorem that $\pi$ and the period are algebraically independent \cite{Ch84}. For elliptic curves without complex multiplication it is the theorem of \cite{OA26} that the two periods and the two quasi-periods are algebraically independent. For K3 surfaces it was known for Picard number $20$, by work of Kreutz, Shen and Vial \cite{KSV}; see also Kawabe \cite{Ka}, who treats the Kummer surfaces of $E\times E$ for a CM elliptic curve $E$. Bost and Charles \cite{BC16} proved that de Rham--Betti classes in the second cohomology of a K3 surface are algebraic, and Kreutz, Shen and Vial \cite{KSV} showed that de Rham--Betti classes on all powers of a hyper-K\"ahler variety of known deformation type and Picard corank at most two are motivated.

In this paper we prove the conjecture, in its absolute Hodge (equivalently, motivated) form, for every K3 surface over a number field. We make the result explicit and extend it to hyper-K\"ahler varieties.

\subsection{K3 surfaces}
Let $X$ be a K3 surface over $K$. Write $H_\B=H^2(X(\C),\Q)$ and $H_\dR=H^2_\dR(X/K)$. Let $\NS(X)\subset H_\B$ be the $\Q$-span of the first Chern classes of line bundles on $X_{\Qbar}$, let $\rho=\dim\NS(X)$, and let $T(X)=\NS(X)^\perp$ be the transcendental part with respect to the cup product. By Zarhin \cite{Za83}, the algebra $E(X)=\End_{\mathrm{Hdg}}(T(X))$ of Hodge endomorphisms is a number field, either totally real or CM. Put
\[
e=[E(X):\Q],\qquad n=\dim_{E(X)}T(X),\qquad\text{so that } en=22-\rho .
\]
Let $\MT(X)\subset\GL(H_\B)$ be the Mumford--Tate group of $H_\B$, and let $\Pi_X\in\GL_{22}(\C)$ be a period matrix of $H^2(X)$ as above.

\begin{thmA}
\begin{enumerate}
\item[(1)] The Zariski closure of $\Pi_X$ over $\Qbar$ is the torsor $P_X$ of absolute Hodge periods of $H^2(X)$ (Definition~\ref{def:torsor}). It is a smooth, geometrically irreducible variety over $\Qbar$, and a torsor under $\MT(X)_{\Qbar}$.
\item[(2)] One has
\[
\trdeg_\Q\Qbar(\Pi_X)=\dim\MT(X)=
\begin{cases}
1+\tfrac12\,e\,n(n-1) & \text{if } E(X) \text{ is totally real},\\[2pt]
1+\tfrac12\,e\,n^2 & \text{if } E(X) \text{ is a CM field}.
\end{cases}
\]
\end{enumerate}
\end{thmA}

In particular, if $E(X)=\Q$, then $\trdeg_\Q\Qbar(\Pi_X)=1+\tfrac12(22-\rho)(21-\rho)$, which is $211$ for $\rho=1$. If $\rho=1$, then $E(X)$ is totally real of degree $1$, $3$ or $7$, and the transcendence degree is correspondingly $211$, $64$ or $22$. The field $\Qbar(\Pi_X)$ contains $2\pi i$ and the periods of $H^0$ and $H^4$, so it is the field generated by all periods of $X$ (Remark~\ref{rem:allperiods}).

The torsor $P_X$ is cut out by explicit equations. Let $\Psi_\B$ and $\Psi_\dR$ be the Gram matrices of the cup product pairing on $H_\B$ and on $H_\dR$ (the latter normalized by the de Rham trace map). For a line bundle $L$ on $X_{\Qbar}$, let $c_1^\B(L)\in H_\B$ and $c_1^\dR(L)\in H_\dR\otimes_K\Qbar$ be its Chern classes. Every $\alpha\in E(X)$, extended by zero on $\NS(X)$, defines an endomorphism $\alpha_\B$ of $H_\B$. It has a unique de Rham counterpart $\alpha_\dR\in\End(H_\dR)\otimes_K\Qbar$ (Proposition~\ref{prop:Edr}). When $E(X)$ is totally real, $T(X)\otimes\Qbar$ decomposes into eigenspaces $T_\sigma$ indexed by the embeddings $\sigma\colon E(X)\to\Qbar$.

\begin{thmB}
The ideal of polynomials with coefficients in $\Qbar$ that vanish at $(\Pi_X,2\pi i)$ is generated by the following relations:
\begin{enumerate}
\item[(R1)] $\Pi_X\,c_1^\dR(L)=2\pi i\,c_1^\B(L)$ for every line bundle $L$ on $X_{\Qbar}$, i.e.\ $\int_\gamma c_1^\dR(L)=2\pi i\,(\gamma\cdot L)$;
\item[(R2)] $\Pi_X^{\,t}\,\Psi_\B\,\Pi_X=(2\pi i)^2\,\Psi_\dR$;
\item[(R3)] $\Pi_X\,\alpha_\dR=\alpha_\B\,\Pi_X$ for every $\alpha\in E(X)$;
\item[(R4)] if $E(X)$ is totally real: $\det\bigl(\Pi_X|_{T_\sigma}\bigr)=a_\sigma\,(2\pi i)^n$ for every embedding $\sigma$, where $a_\sigma\in\Qbar^\times$ are constants whose squares are explicit ratios of discriminants (Lemma~\ref{lem:R4}).
\end{enumerate}
\end{thmB}

The precise statement, in the coordinate ring of $\GL_{22}\times\Gm$ over $\Qbar$, is Theorem~\ref{thm:B}. Relation (R2) is the matrix form of the quadratic relations of Riemann type. Relations (R1) and (R3) come from algebraic cycles on $X$ and on $X\times X$, assuming the Hodge conjecture for the latter in the case of (R3). Relation (R4) singles out a connected component.

\begin{thmC}
Let $\omega$ be a nonzero global $2$-form on $X$ and let $\Lambda_\omega=\{\int_\gamma\omega:\gamma\in H_2(X(\C),\Z)\}$.
\begin{enumerate}
\item[(1)] The $\Qbar$-vector space spanned by $\Lambda_\omega$ has dimension $n$.
\item[(2)] $\trdeg_\Q\Qbar(\Lambda_\omega)=n-1$ if $E(X)$ is totally real and $n$ if $E(X)$ is CM. The ratios $\int_\gamma\omega/\int_{\gamma'}\omega$ generate a field of transcendence degree $n-2$, resp.\ $n-1$.
\item[(3)] $2\pi i$ is transcendental over $\Qbar(\Lambda_\omega)$.
\item[(4)] Every nonzero element of $\Qbar\Lambda_\omega$ is transcendental. In particular each period $\int_\gamma\omega$ is either $0$ or transcendental.
\item[(5)] The ratios of the nonzero periods of $\omega$ are all algebraic if and only if $X$ has complex multiplication, i.e.\ $\MT(X)$ is commutative.
\end{enumerate}
\end{thmC}

Assertion (5) recovers a theorem of Tretkoff \cite{Tr}. Our next result concerns de Rham--Betti classes in the sense of \cite{BC16,KSV}.

\begin{thmD}
Let $r\geq1$ and $j,k\in\Z$, and let $t\in H^j(X^r(\C),\Q)\otimes\Qbar$ be such that $(2\pi i)^kt$ lies in $\varpi_{X^r}\bigl(H^j_\dR(X^r/K)\otimes_K\Qbar\bigr)$. Then $t$ is a $\Qbar$-linear combination of rational Hodge classes of type $(k,k)$; in particular $t=0$ unless $j=2k$, and $t$ is a $\Qbar$-linear combination of motivated cycles in the sense of Andr\'e. Consequently, Grothendieck's period conjecture for $X$, in the formulation of \cite[Conj.~1.1]{Ka}, is equivalent to the Hodge conjecture for all powers of $X$.
\end{thmD}

\subsection{Hyper-K\"ahler varieties}
Let $X$ be a projective hyper-K\"ahler variety over $K$, of dimension $2m$. That is, $X_\C$ is simply connected and $H^0(X_\C,\Omega^2)$ is spanned by a symplectic form. Let $q$ be the Beauville--Bogomolov--Fujiki form on $H^2(X(\C),\Q)$ \cite{Be83,Fu87}, and let $T(X)$ be the $q$-orthogonal complement of $\NS(X)$. Define $E(X)$, $e$ and $n$ as before, so that $en=b_2(X)-\rho$.

\begin{thmE}
Assume $b_2(X)\geq4$. Then Theorems A, B and C hold for $H^2(X)$, with $22$ replaced by $b_2(X)$ and the cup product replaced by $q$. If $E(X)=\Q$, the assumption $b_2(X)\geq4$ is not needed.
\end{thmE}

\begin{thmF}
Let $\Pi$ be a period matrix of the total cohomology $H^*(X)=\bigoplus_kH^k(X)$.
\begin{enumerate}
\item[(1)] $\trdeg_\Q\Qbar(\Pi)\geq\dim\MT(H^*(X))$.
\item[(2)] Suppose that the Andr\'e motive of $X$ is abelian. This holds if $X$ is of $\mathrm{K3}^{[m]}$, generalized Kummer, $\mathrm{OG6}$ or $\mathrm{OG10}$ deformation type \cite{So,FFZ21}. Then the Zariski closure of $\Pi$ over $\Qbar$ is the torsor of absolute Hodge periods of $H^*(X)$, and equality holds in (1). The conclusion of Theorem~D holds for all powers of $X$. The periods of $H^{\mathrm{ev}}(X)=\bigoplus_kH^{2k}(X)$ are algebraic over the field generated by the periods of $H^2(X)$.
\end{enumerate}
\end{thmF}

\subsection{Method}
The proofs combine three deep inputs with Zarhin's description of the Hodge group and a number of explicit computations.

The first input is the period orbit theorem \cite[Theorem~7.3]{OA26}. Let $G\subset\GL(H^k(X(\C),\Q))$ be the $\Q$-form of the identity component of the Zariski closure of the $2$-adic Galois image. Then every polynomial over $\Qbar$ that vanishes at $\Pi$ also vanishes at $g\Pi$ for all $g\in G(\C)$.

The second input is the Mumford--Tate conjecture for K3 surfaces, due to Tankeev \cite{Ta90,Ta95} and Andr\'e \cite{An96a}, which identifies $G$ with $\MT(X)$. It is usually stated for the twisted structure $H^2(X)(1)$, and we need it for $H^2(X)$ itself. Lemma~\ref{lem:untwist} deduces the untwisted form from the twisted one using Deligne's purity theorem.

Together, the first two inputs show that the $\Qbar$-Zariski closure of $\Pi_X$ contains the orbit $\MT(X)(\C)\cdot\Pi_X$. The third input bounds the closure from above. It is the fact, going back to Deligne's work on the Kuga--Satake construction \cite{De72} and refined by Andr\'e \cite{An96a,An96b}, that Hodge classes in the tensor algebra of $H^2(X)$ are absolutely Hodge. In the proof of Theorem~B we use it only through the de Rham realization of the Hodge endomorphisms of $T(X)$, and not at all when $E(X)=\Q$. It shows that the closure is contained in the variety cut out by (R1)--(R4). By Zarhin's theorem, this variety is a single orbit of $\MT(X)(\C)$. The sandwich closes, and everything else in the paper consists of making it explicit and exploiting it.

\subsection{Organization}
In Section~\ref{sec:prelim} we recall the orbit theorem and set up the general formalism: period matrices and their Zariski closures, Mumford--Tate groups, de~Rham--Betti tensors and period torsors. It ends with a general criterion (Theorem~\ref{thm:criterion}). Section~\ref{sec:K3type} treats Hodge structures of K3 type. Section~\ref{sec:galois} treats the Mumford--Tate conjecture. Section~\ref{sec:relations} constructs the relations (R1)--(R4) and the scheme they define. Section~\ref{sec:proofsAB} proves Theorems A and B, and Section~\ref{sec:consequences} proves Theorems C and D and discusses examples. Section~\ref{sec:HK} treats hyper-K\"ahler varieties and varieties with $h^{2,0}=1$. Appendix~\ref{app:groups} proves the facts about algebraic groups that we use.

\subsection{Conventions}
Throughout, $K\subset\C$ is a number field and $\Qbar$ is the algebraic closure of $\Q$ in $\C$; we write $\Gamma_K=\Gal(\Qbar/K)$. Varieties over $\Qbar$ are identified with their sets of complex points whenever this is harmless. Since $\Qbar$ is algebraically closed, a reduced closed subscheme of an affine $\Qbar$-variety is determined by its set of complex points, and a morphism between reduced $\Qbar$-varieties is determined by its effect on complex points. For a finite-dimensional vector space $V$ and integers $a,b\geq0$ we write $\cT^{a,b}(V)=V^{\otimes a}\otimes(V^\vee)^{\otimes b}$, and $\cT(V)=\bigoplus_{a,b}\cT^{a,b}(V)$.

\section{Periods, Mumford--Tate groups and period torsors}\label{sec:prelim}

\subsection{The comparison isomorphism}\label{ss:comparison}
Let $X$ be a smooth projective geometrically connected variety of dimension $d$ over $K$. For $k\ge0$ put
\[
H^k_\B(X)=H^k(X(\C),\Q),\qquad H^k_\dR(X)=H^k(X,\Omega^\bullet_{X/K}),
\]
where $X(\C)$ is computed with respect to the given embedding $K\subset\C$. Let $c\colon H^k_\B(X)\otimes_\Q\C\to H^k_\dR(X)\otimes_K\C$ be Grothendieck's comparison isomorphism \cite{Gr66}, and let $\varpi=\varpi_X=c^{-1}$. We call $\varpi$ the \emph{period isomorphism}. If $(\epsilon_i)$ is a $\Q$-basis of $H^k_\B(X)$ with dual basis $(\gamma_i)$ of $H_k(X(\C),\Q)$, and $(\omega_j)$ is a $K$-basis of $H^k_\dR(X)$, the \emph{period matrix} is $\Pi=(\Pi_{ij})$ with $\varpi(\omega_j)=\sum_i\Pi_{ij}\epsilon_i$, that is $\Pi_{ij}=\langle\gamma_i,\varpi(\omega_j)\rangle=\int_{\gamma_i}\omega_j$. A change of bases replaces $\Pi$ by $A\Pi B$ with $A\in\GL_N(\Q)$ and $B\in\GL_N(K)$. Hence the field $\Qbar(\Pi)\subset\C$ generated over $\Qbar$ by the entries of $\Pi$ depends only on $(X,k)$. Since $\det\Pi\in\Qbar(\Pi)^\times$, it is also the field generated by the entries of $\Pi^{-1}$, the matrix of $c$.

We shall use the following standard compatibilities; see \cite[I,~\S1]{DMOS} and \cite[Ch.~5]{HMS17}.
\begin{enumerate}
\item[(C1)] $\varpi$ is compatible with cup products and with the K\"unneth decomposition: for smooth projective $X,Y$ over $K$, $\varpi_{X\times Y}=\varpi_X\otimes\varpi_Y$.
\item[(C2)] $\varpi$ carries the Hodge filtration $F^\bullet H^k_\dR(X)\otimes_K\C$ onto the Hodge filtration $F^\bullet\bigl(H^k_\B(X)\otimes\C\bigr)$.
\item[(C3)] For a cycle $Z$ of codimension $p$ on $X_{\Qbar}$ with de Rham class $\cl_\dR(Z)\in H^{2p}_\dR(X)\otimes_K\Qbar$ and topological class $\cl_\B(Z)\in H^{2p}_\B(X)$, one has $\varpi(\cl_\dR(Z))=(2\pi i)^p\cl_\B(Z)$. Here the sign convention for $\cl_\B$ is fixed once and for all, and it plays no role below.
\item[(C4)] If $\tr_\dR\colon H^{2d}_\dR(X)\to K$ and $\tr_\B\colon H^{2d}_\B(X)\to\Q$ are the trace maps, normalized so that a point has trace $1$, then $\tr_\B(\varpi(z))=(2\pi i)^d\tr_\dR(z)$ for all $z\in H^{2d}_\dR(X)\otimes\C$.
\end{enumerate}
Property (C4) follows from (C3) applied to a point, since $H^{2d}$ is one-dimensional.

For $a,b\ge0$ the period isomorphism induces $\varpi^{a,b}=\varpi^{\otimes a}\otimes\bigl((\varpi^\vee)^{-1}\bigr)^{\otimes b}\colon\cT^{a,b}(H_\dR)\otimes\C\to\cT^{a,b}(H_\B)\otimes\C$. Similarly, $g\in\GL(H_\B)(\C)$ acts on $\cT^{a,b}(H_\B)\otimes\C$, and $(g\varpi)^{a,b}=g\cdot\varpi^{a,b}$. On $\cT^{1,1}=\End$ this action is $f\mapsto\varpi f\varpi^{-1}$.

Finally, let $\ell$ be a prime. By Artin's comparison theorem, $H^k_\ell(X)=H^k_\et(X_{\Qbar},\Q_\ell)$ is identified with $H^k_\B(X)\otimes\Q_\ell$, using the embedding $\Qbar\subset\C$. This transports the action of $\Gamma_K$ to a continuous representation $\rho_\ell\colon\Gamma_K\to\GL(H^k_\B(X)\otimes\Q_\ell)$. We write $G_\ell(H^k(X))$ for the Zariski closure of its image, and $G_\ell(H^k(X))^\circ$ for the identity component. The latter does not change if $K$ is replaced by a finite extension.

\subsection{Zariski closures}
Let $N=\dim H^k_\B(X)$ and view $\Pi$ as a complex point of the affine $\Qbar$-variety $\GL_{N,\Qbar}=\Spec\Qbar[x_{ij}][\det(x)^{-1}]$. Let
\[
\cI(\Pi)=\{f\in\Qbar[x_{ij}][\det(x)^{-1}]: f(\Pi)=0\}
\]
and let $Z(\Pi)\subset\GL_{N,\Qbar}$ be its zero locus, the \emph{$\Qbar$-Zariski closure} of $\Pi$. More generally, for a point $p$ of an affine $\Qbar$-variety $W$ we write $Z(p)$ for the zero locus of the ideal of functions on $W$, defined over $\Qbar$, that vanish at $p$.

\begin{lemma}\label{lem:closure}
\begin{enumerate}
\item[(a)] $\cI(\Pi)$ is a prime ideal, and $Z(\Pi)$ is an irreducible $\Qbar$-variety.
\item[(b)] $\dim Z(\Pi)=\trdeg_{\Qbar}\Qbar(\Pi)=\trdeg_\Q\Qbar(\Pi)$.
\item[(c)] If $W\subset\GL_{N,\Qbar}$ is a closed subvariety defined over $\Qbar$ and $\Pi\in W(\C)$, then $Z(\Pi)\subset W$.
\item[(d)] If $\phi\colon\GL_{N,\Qbar}\to W'$ is a morphism of affine $\Qbar$-varieties, then $Z(\phi(\Pi))$ is the Zariski closure of $\phi(Z(\Pi))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Evaluation at $\Pi$ induces an injection $\Qbar[x_{ij}][\det(x)^{-1}]/\cI(\Pi)\hookrightarrow\C$, whose image is the domain $\Qbar[\Pi_{ij}][\det(\Pi)^{-1}]$. (b) The fraction field of this domain is $\Qbar(\Pi)$, because $\det(\Pi)^{-1}\in\Qbar(\Pi)$. The dimension of an affine variety over a field equals the transcendence degree of its function field, by Noether normalization. The transcendence degree over $\Qbar$ equals that over $\Q$ because $\Qbar/\Q$ is algebraic. (c) The ideal of $W$ consists of functions over $\Qbar$ vanishing at $\Pi$, so it is contained in $\cI(\Pi)$. (d) A function $f$ on $W'$ over $\Qbar$ vanishes at $\phi(\Pi)$ if and only if $f\circ\phi\in\cI(\Pi)$, if and only if $f\circ\phi$ vanishes on $Z(\Pi)$, if and only if $f$ vanishes on $\phi(Z(\Pi))$.
\end{proof}

\subsection{Mumford--Tate groups}
Let $V$ be a polarizable pure $\Q$-Hodge structure of weight $w$, with $h\colon\mathbb S=\Res_{\C/\R}\Gm\to\GL(V_\R)$ normalized so that $h(z)$ acts on $V^{p,q}$ by $z^{-p}\bar z^{-q}$. The \emph{Mumford--Tate group} $\MT(V)$ is the smallest algebraic subgroup of $\GL(V)$ over $\Q$ whose real points contain $h(\C^\times)$. The \emph{Hodge group} $\Hdg(V)$ is the smallest one whose real points contain $h(U(1))$, where $U(1)=\{z:|z|=1\}$. A \emph{Hodge tensor} of $V$ is an element of some $\cT^{a,b}(V)$ which is of type $(0,0)$ in $\cT^{a,b}(V)\otimes\C$. If $w\neq0$, nonzero Hodge tensors only exist in $\cT^{a,a}(V)$.

\begin{lemma}\label{lem:MT}
\begin{enumerate}
\item[(a)] $\MT(V)$ and $\Hdg(V)$ are connected and reductive.
\item[(b)] If $w\ne0$, then $\MT(V)=\Gm\cdot\Hdg(V)$, where $\Gm$ denotes the scalars.
\item[(c)] $\MT(V)$ is the subgroup of $\GL(V)$ fixing all Hodge tensors of $V$.
\item[(d)] A vector $t\in\cT^{a,b}(V)$ is fixed by $\MT(V)$ if and only if it is a Hodge tensor.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The identity component $\MT(V)^\circ$ is defined over $\Q$. Its real points contain the image of the connected group $\mathbb S(\R)$, so by minimality $\MT(V)=\MT(V)^\circ$; the same argument applies to $\Hdg$. Reductivity follows from polarizability \cite[I, \S3]{DMOS}. (b) We have $h(\C^\times)=h(\R^\times)h(U(1))$, and $h(r)=r^{-w}$ for $r\in\R^\times$. Hence $\Gm\cdot\Hdg(V)$ is a $\Q$-subgroup whose real points contain $h(\C^\times)$, so it contains $\MT(V)$. Conversely, $\MT(V)$ contains the Zariski closure of $\{r^{-w}\}$, which is $\Gm$ because $w\neq0$. It also contains $\Hdg(V)$ by minimality, since $h(U(1))\subset h(\C^\times)$. (d) For $t\in\cT^{a,b}(V)$, the stabilizer of $t$ is a $\Q$-subgroup of $\GL(V)$. It contains $h(\C^\times)$ if and only if $h(z)t=t$ for all $z$, that is, if and only if $t$ has type $(0,0)$. Hence $\MT(V)$ fixes $t$ if and only if $t$ is a Hodge tensor. (c) By (a) and Lemma~\ref{lem:chevalley}, $\MT(V)$ is the subgroup of $\GL(V)$ fixing all $\MT(V)$-invariant tensors. By (d), these are exactly the Hodge tensors.
\end{proof}

\subsection{De Rham--Betti tensors and period torsors}\label{ss:torsor}
Let $H=H^k(X)$, with realizations $H_\B$ and $H_\dR$.

\begin{definition}\label{def:dRB}
A tensor $t\in\cT^{a,b}(H_\B)\otimes\Qbar$ is \emph{de Rham--Betti} if
\[
s_t:=(\varpi^{a,b})^{-1}(t)\in\cT^{a,b}(H_\dR)\otimes_K\Qbar .
\]
We say that $H$ has \emph{property (AH)} if every Hodge tensor of $H_\B$ is de Rham--Betti.
\end{definition}

By Deligne \cite[I, Prop.~2.9]{DMOS}, the de Rham component of an absolute Hodge class on a variety defined over $K$ is defined over $\Qbar$. Hence every absolute Hodge tensor of $H$ is de Rham--Betti, and $H$ has property (AH) as soon as all Hodge tensors of $H_\B$ are absolutely Hodge. Motivated cycles in the sense of Andr\'e \cite{An96b} are absolutely Hodge, so it also suffices that all Hodge tensors be motivated.

\begin{definition}\label{def:torsor}
Assume that $H$ has property (AH). The \emph{torsor of absolute Hodge periods} of $H$ is the closed subvariety
\[
P_H=\bigl\{\varpi'\in\Isom(H_\dR\otimes_K\Qbar,H_\B\otimes_\Q\Qbar):\ \varpi'^{\,a,b}(s_t)=t\ \text{for all Hodge tensors } t\in\cT^{a,b}(H_\B)\bigr\}.
\]
After the choice of bases, $\Isom(H_\dR\otimes\Qbar,H_\B\otimes\Qbar)$ is identified with $\GL_{N,\Qbar}$. The equations defining $P_H$ have coefficients in $\Qbar$, and finitely many of them suffice by noetherianity.
\end{definition}

\begin{proposition}\label{prop:torsor}
Assume that $H$ has property (AH).
\begin{enumerate}
\item[(a)] $\Pi\in P_H(\C)$, and $P_H(\C)=\MT(H_\B)(\C)\cdot\Pi$.
\item[(b)] For every $\varpi_0\in P_H(\Qbar)$, the map $g\mapsto g\varpi_0$ is an isomorphism of $\Qbar$-varieties $\MT(H_\B)_{\Qbar}\to P_H$, and $P_H(\Qbar)\ne\emptyset$. In particular $P_H$ is smooth and geometrically irreducible, of dimension $\dim\MT(H_\B)$.
\item[(c)] $Z(\Pi)\subset P_H$. In particular $\trdeg_\Q\Qbar(\Pi)\le\dim\MT(H_\B)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By definition $\Pi^{a,b}(s_t)=t$, so $\Pi\in P_H(\C)$. If $g\in\MT(H_\B)(\C)$, then $g$ fixes every Hodge tensor $t$ by Lemma~\ref{lem:MT}(c), so $(g\Pi)^{a,b}(s_t)=g\cdot t=t$, and hence $g\Pi\in P_H(\C)$. Conversely, let $\varpi'\in P_H(\C)$ and $g=\varpi'\Pi^{-1}\in\GL(H_\B)(\C)$. For every Hodge tensor $t$ we have $g\cdot t=\varpi'^{\,a,b}((\Pi^{a,b})^{-1}t)=\varpi'^{\,a,b}(s_t)=t$. The stabilizer of the set of Hodge tensors is the algebraic group $\MT(H_\B)$ by Lemma~\ref{lem:MT}(c), so $g\in\MT(H_\B)(\C)$.

(b) $P_H$ is defined over $\Qbar$ and has a complex point, so its ideal is proper, and by the Nullstellensatz it has a $\Qbar$-point. Let $\varpi_0\in P_H(\Qbar)$. The argument of (a), with $\varpi_0$ in place of $\Pi$, shows that $P_H(\C)=\MT(H_\B)(\C)\varpi_0$. The morphisms $g\mapsto g\varpi_0$ and $\varpi'\mapsto\varpi'\varpi_0^{-1}$ between the reduced $\Qbar$-varieties $\MT(H_\B)_{\Qbar}$ and $P_H$ are inverse to each other on complex points, hence inverse isomorphisms. Finally, $\MT(H_\B)$ is smooth and connected (Lemma~\ref{lem:MT}(a)).

(c) This follows from (a), Lemma~\ref{lem:closure}(c) and (b).
\end{proof}

\subsection{The orbit theorem}
We recall the result of \cite{OA26} that provides the lower bound.

\begin{theorem}[{\cite[Theorem~7.3]{OA26}}]\label{thm:orbit}
Let $X$ be a smooth projective variety over a number field $K\subset\C$, and let $H$ be $H^k(X)$ for some $k$, or a finite direct sum of such groups.
\begin{enumerate}
\item[(a)] There is an algebraic subgroup $G_H\subset\GL(H_\B)$ over $\Q$ such that $G_H\otimes_\Q\Q_2=G_2(H)^\circ$ inside $\GL(H_\B\otimes\Q_2)$.
\item[(b)] Every polynomial with coefficients in $\Qbar$ in the entries of a period matrix $\Pi$ of $H$ which vanishes at $\Pi$ vanishes at $g\Pi$ for all $g\in G_H(\C)$. In particular $Z(\Pi)\supset G_H(\C)\cdot\Pi$, and $\trdeg_\Q\Qbar(\Pi)\ge\dim G_H$.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:orbit}
In \cite{OA26} the statement is made for \emph{compatibly presented systems} over a number field \cite[\S8.1]{OA26}. These are built from Tate objects and the cohomology of smooth quasi-projective varieties by sums, tensor products and subquotients, with compatible Betti, de Rham and $2$-adic realizations. The groups $H^k(X)$ of a smooth projective variety, and their finite direct sums, are such systems. The comparison $c_U$ of \cite{OA26} goes from Betti to de Rham cohomology, and the matrix denoted there by $c_U^{-1}$, in rational Betti and algebraic de Rham bases, is our period matrix $\Pi$. The group acts on $\Pi$ through its action on Betti cohomology. By Lemma~\ref{lem:descent}, the $\Q$-form $G_H$ in (a) is unique.
\end{remark}

\subsection{A criterion}
Combining Proposition~\ref{prop:torsor} with Theorem~\ref{thm:orbit} gives the following criterion.

\begin{theorem}\label{thm:criterion}
Let $H$ be as in Theorem~\ref{thm:orbit}. Assume that $H$ has property (AH), and that the Mumford--Tate conjecture holds for $H$ at the prime $2$:
\[
G_2(H)^\circ=\MT(H_\B)\otimes_\Q\Q_2\quad\text{inside }\GL(H_\B\otimes\Q_2).
\]
Then $Z(\Pi)=P_H$, and $\trdeg_\Q\Qbar(\Pi)=\dim\MT(H_\B)$.
\end{theorem}

\begin{proof}
By the hypothesis and Theorem~\ref{thm:orbit}(a), $G_H\otimes\Q_2=\MT(H_\B)\otimes\Q_2$, so $G_H=\MT(H_\B)$ by Lemma~\ref{lem:descent}. Theorem~\ref{thm:orbit}(b) and Proposition~\ref{prop:torsor}(a) give $Z(\Pi)\supset\MT(H_\B)(\C)\Pi=P_H(\C)$. Proposition~\ref{prop:torsor}(c) gives $Z(\Pi)\subset P_H$. The formula for the transcendence degree follows from Lemma~\ref{lem:closure}(b) and Proposition~\ref{prop:torsor}(b).
\end{proof}

\begin{remark}\label{rem:sandwich}
Without the Mumford--Tate conjecture, but assuming property (AH), the same argument gives $\dim G_2(H)^\circ\le\trdeg_\Q\Qbar(\Pi)\le\dim\MT(H_\B)$. Theorem~\ref{thm:criterion} applies, for instance, to $H^1$ of an abelian variety satisfying the Mumford--Tate conjecture, by Deligne's theorem that Hodge classes on abelian varieties are absolutely Hodge \cite[I, Thm.~2.11]{DMOS}. We do not pursue this here.
\end{remark}

\section{Hodge structures of K3 type}\label{sec:K3type}

\subsection{The setting}\label{ss:setting}
Throughout this section, $H$ is a pure $\Q$-Hodge structure of weight $2$ with $\dim H^{2,0}=1$, and $\psi\colon H\times H\to\Q$ is a nondegenerate symmetric bilinear form such that:
\begin{enumerate}
\item[(i)] $\psi$ is a morphism of Hodge structures $H\otimes H\to\Q(-2)$, i.e.\ $\psi(H^{p,q},H^{p',q'})=0$ unless $(p+p',q+q')=(2,2)$;
\item[(ii)] $\psi(\omega,\bar\omega)>0$ for $0\ne\omega\in H^{2,0}$;
\item[(iii)] the subspace $\NS=H\cap H^{1,1}$ of rational classes of type $(1,1)$ is nonzero, $\psi|_{\NS}$ is nondegenerate, and $\psi$ restricted to $T:=\NS^\perp$ polarizes $T$ up to sign.
\end{enumerate}
The examples to keep in mind are $H^2(X(\C),\Q)$ with the cup product for a K3 surface $X$ over a number field (Hodge index theorem), and $H^2(X(\C),\Q)$ with the Beauville--Bogomolov--Fujiki form for a projective hyper-K\"ahler variety (Section~\ref{sec:HK}). In both cases $\NS\ne0$ because $X$ is projective.

\begin{lemma}\label{lem:T}
\begin{enumerate}
\item[(a)] $H=\NS\oplus T$ is an orthogonal decomposition into sub-Hodge structures, $\NS\otimes\C\subset H^{1,1}$, $H^{2,0}\subset T\otimes\C$, and $\psi|_T$ is nondegenerate.
\item[(b)] $T$ is an irreducible Hodge structure.
\item[(c)] $\Hdg(H)$ acts trivially on $\NS$ and preserves $T$, and restriction to $T$ is an isomorphism $\Hdg(H)\xrightarrow\sim\Hdg(T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\psi|_{\NS}$ is nondegenerate, $H=\NS\oplus\NS^\perp$ as $\Q$-vector spaces, and $\psi|_T$ is nondegenerate. $\NS$ is a sub-Hodge structure of type $(1,1)$. Since $\psi$ is a morphism of Hodge structures, the orthogonal of a sub-Hodge structure is a sub-Hodge structure. By (i), $H^{2,0}$ is orthogonal to $H^{1,1}\supset\NS\otimes\C$, so $H^{2,0}\subset T\otimes\C$.

(b) Let $W\subset T$ be a sub-Hodge structure. If $W^{2,0}=0$, then $W^{0,2}=\overline{W^{2,0}}=0$, so $W$ consists of rational $(1,1)$-classes and $W\subset\NS\cap T=0$. Otherwise $W^{2,0}=H^{2,0}$, since the latter is one-dimensional. In that case let $W'=W^\perp\cap T$, a sub-Hodge structure of $T$. If $W'^{2,0}\neq0$, then a generator $\omega$ of $H^{2,0}$ lies in $W'\otimes\C$, and $\bar\omega\in W\otimes\C$ because $W$ is rational, so $\psi(\omega,\bar\omega)=0$, contradicting (ii). Hence $W'^{2,0}=0$ and, as before, $W'=0$. Since $\psi|_T$ is nondegenerate, $\dim W\geq\dim T$, so $W=T$.

(c) $h(U(1))$ acts on classes of type $(1,1)$ by $z^{-1}\bar z^{-1}=1$. The subgroup of $\GL(H)$ acting trivially on $\NS$ and preserving $T$ is defined over $\Q$ and contains $h(U(1))$, so it contains $\Hdg(H)$. The restriction map $\Hdg(H)\to\GL(T)$ is therefore injective. Its image is a $\Q$-subgroup containing $h_T(U(1))$, so it contains $\Hdg(T)$. Conversely, $\{\id_{\NS}\}\times\Hdg(T)$ is a $\Q$-subgroup of $\GL(H)$ containing $h(U(1))$, so it contains $\Hdg(H)$.
\end{proof}

\subsection{Zarhin's theorem}
For a number field $E$ which is totally real or CM, write $\alpha\mapsto\alpha^\ast$ for the identity in the first case and for complex conjugation in the second. Let $E_0\subset E$ be the fixed field of $\ast$.

\begin{theorem}[Zarhin {\cite{Za83}}; see also {\cite[Ch.~3, \S3.3]{Hu16}}, {\cite[\S\S2--3]{vG00}}]\label{thm:zarhin}
Let $T$ be as in Lemma~\ref{lem:T}, and let $E=\End_{\mathrm{Hdg}}(T)$.
\begin{enumerate}
\item[(a)] $E$ is a number field, either totally real or CM, and $\psi(\alpha x,y)=\psi(x,\alpha^\ast y)$ for all $\alpha\in E$ and $x,y\in T$.
\item[(b)] $\Hdg(T)$ is the identity component of the centralizer of $E$ in the orthogonal group $\Or(T,\psi)$. Explicitly, let $\Phi\colon T\times T\to E$ be the unique form which is $E$-linear in the first variable and $\ast$-linear in the second, with $\psi=\tr_{E/\Q}\circ\Phi$. Then $\Hdg(T)=\Res_{E/\Q}\SO(T,\Phi)$ if $E$ is totally real, and $\Hdg(T)=\Res_{E_0/\Q}\U(T,\Phi)$ if $E$ is CM.
\item[(c)] If $E$ is totally real, then $n=\dim_ET\ge3$.
\end{enumerate}
\end{theorem}

\begin{proof}[Comments on the proof]
Parts (a) and (b) are \cite{Za83}. The equivalence of the two descriptions in (b) is Lemma~\ref{lem:centralizer}. For (c): if $n=1$, then $\SO(T,\Phi)$ is trivial, so $\Hdg(T)=1$ and $T$ would be of type $(1,1)$, which is absurd. If $n=2$, then $\Hdg(T)$, and hence $\MT(T)=\Gm\cdot\Hdg(T)$, is a torus. Tori over $\Q$ are unirational, so $\MT(T)(\Q)$ is Zariski dense in $\MT(T)$. Its $\Q$-linear span $F\subset\End(T)$ is a commutative subalgebra commuting with $\MT(T)$, hence $F\subset E$, and $F$ is a field. Every $F$-subspace of $T$ is stable under $\MT(T)(\Q)\subset F$, hence under $\MT(T)$, so $T$ is one-dimensional over $F$ by Lemma~\ref{lem:T}(b). Thus $[E:\Q]\ge[F:\Q]=\dim T=2[E:\Q]$, a contradiction.
\end{proof}

From now on we fix $E$, $e=[E:\Q]$, $n=\dim_ET$ and $\Sigma=\Hom(E,\Qbar)=\Hom(E,\C)$.

\begin{proposition}\label{prop:MTH}
Let $\chi\colon\MT(H)\to\Gm$ be the character by which $\MT(H)$ acts on $\NS$; it is well defined by (a) below. The morphism
\[
\Gm\times\Hdg(T)\longrightarrow\GL(H),\qquad(\lambda,h)\longmapsto\lambda\,(\id_{\NS}\oplus h)
\]
is an isomorphism onto $\MT(H)$, with inverse $g\mapsto(\chi(g),\chi(g)^{-1}g|_T)$. In particular:
\begin{enumerate}
\item[(a)] every $g\in\MT(H)$ preserves $\NS$ and $T$, and acts on $\NS$ by the scalar $\chi(g)$;
\item[(b)] $\dim\MT(H)=1+d(E,n)$, where $d(E,n)=\tfrac12en(n-1)$ if $E$ is totally real and $d(E,n)=\tfrac12en^2$ if $E$ is CM.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:MT}(b) and Lemma~\ref{lem:T}(c), $\MT(H)=\Gm\cdot\Hdg(H)=\{\lambda(\id_{\NS}\oplus h)\}$. The map in the statement is a homomorphism, since scalars are central, and it is surjective onto $\MT(H)$. Its kernel consists of the pairs $(\lambda,h)$ with $\lambda\id_{\NS}=\id_{\NS}$ and $\lambda h=\id_T$. Since $\NS\ne0$, this forces $\lambda=1$ and $h=1$, also scheme-theoretically. In characteristic zero, a homomorphism of smooth algebraic groups with trivial kernel is a closed immersion \cite[Ch.~5]{Mi17}, so the map is an isomorphism onto its image $\MT(H)$. This gives (a), and the formula for the inverse. For (b), $\dim\Res_{E/\Q}\SO(T,\Phi)=e\cdot\dim\SO_n=\tfrac12en(n-1)$. In the CM case, $\U(T,\Phi)\otimes_{E_0,\tau}\C\cong\GL_n$ for each embedding $\tau$ of $E_0$ (Lemma~\ref{lem:centralizer}), so $\dim\Res_{E_0/\Q}\U(T,\Phi)=[E_0:\Q]n^2=\tfrac12en^2$.
\end{proof}

\subsection{Eigenspaces}
Since $E\otimes_\Q\Qbar\cong\Qbar^\Sigma$, the free $E$-module $T$ of rank $n$ decomposes as
\[
T\otimes_\Q\Qbar=\bigoplus_{\sigma\in\Sigma}T_\sigma,\qquad T_\sigma=\{x:\ \alpha x=\sigma(\alpha)x\ \text{for all } \alpha\in E\},\qquad\dim T_\sigma=n .
\]
For $\sigma\in\Sigma$, put $\sigma^\ast=\sigma\circ\ast$. Since complex conjugation commutes with every embedding of a CM field, this is $\sigma$ in the totally real case and $\bar\sigma$ in the CM case.

\begin{lemma}\label{lem:eigen}
\begin{enumerate}
\item[(a)] $\psi(T_\sigma,T_\tau)=0$ unless $\tau=\sigma^\ast$, and $\psi$ induces a perfect pairing $T_\sigma\times T_{\sigma^\ast}\to\Qbar$. In the totally real case $\psi|_{T_\sigma}$ is nondegenerate. In the CM case $T_\sigma$ is totally isotropic.
\item[(b)] There is a unique $\sigma_0\in\Sigma$ with $H^{2,0}\subset T_{\sigma_0}\otimes\C$, and $\psi(\omega,\omega)=0$ for $\omega\in H^{2,0}$.
\item[(c)] Let $\Or_E(T)\subset\Or(T,\psi)$ be the centralizer of $E$. Then $\Or_E(T)(\C)$ is the group of automorphisms $h$ of $T\otimes\C$ that preserve every $T_\sigma\otimes\C$ and satisfy $\psi(hx,hy)=\psi(x,y)$. In the totally real case $\Or_E(T)(\C)=\prod_\sigma\Or(T_\sigma\otimes\C,\psi)$ and $\Hdg(T)(\C)=\prod_\sigma\SO(T_\sigma\otimes\C,\psi)$. In the CM case, choose a CM type $\Sigma^+\subset\Sigma$. Then restriction to $\bigoplus_{\sigma\in\Sigma^+}T_\sigma$ is an isomorphism $\Hdg(T)(\C)=\Or_E(T)(\C)\cong\prod_{\sigma\in\Sigma^+}\GL(T_\sigma\otimes\C)$. Here $h|_{T_{\bar\sigma}}$ is the inverse transpose of $h|_{T_\sigma}$ with respect to the pairing of (a).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $x\in T_\sigma$, $y\in T_\tau$ and $\alpha\in E$, Theorem~\ref{thm:zarhin}(a) gives $\sigma(\alpha)\psi(x,y)=\psi(\alpha x,y)=\psi(x,\alpha^\ast y)=\tau(\alpha^\ast)\psi(x,y)$. If $\tau\neq\sigma^\ast$, then $\sigma\neq\tau\circ\ast$, and choosing $\alpha$ with $\sigma(\alpha)\neq\tau(\alpha^\ast)$ shows $\psi(x,y)=0$. Since $\psi\otimes\Qbar$ is nondegenerate on $T\otimes\Qbar=\bigoplus T_\sigma$, the induced pairings $T_\sigma\times T_{\sigma^\ast}\to\Qbar$ are perfect. The remaining assertions are the special cases $\sigma^\ast=\sigma$ and $\sigma^\ast\ne\sigma$.

(b) Hodge endomorphisms preserve $H^{2,0}$, which is one-dimensional, so $E$ acts on it through a homomorphism $\sigma_0\colon E\to\C$. Then $H^{2,0}\subset T_{\sigma_0}\otimes\C$, and $\sigma_0$ is unique because the $T_\sigma$ are independent. The vanishing of $\psi(\omega,\omega)$ follows from (i) of \S\ref{ss:setting}.

(c) An automorphism of $T\otimes\C$ commutes with $E$ if and only if it preserves every eigenspace $T_\sigma\otimes\C$. The descriptions of $\Or_E(T)(\C)$ follow from (a). In the totally real case, the identity component of $\prod_\sigma\Or(T_\sigma\otimes\C)$ is $\prod_\sigma\SO(T_\sigma\otimes\C)$, which equals $\Hdg(T)(\C)$ by Theorem~\ref{thm:zarhin}(b). In the CM case, an element $h$ preserving all $T_\sigma$ is a $\psi$-isometry if and only if, for each $\sigma\in\Sigma^+$, $h|_{T_{\bar\sigma}}$ is the inverse transpose of $h|_{T_\sigma}$ under the perfect pairing $T_\sigma\times T_{\bar\sigma}\to\C$. The group of such $h$ is $\prod_{\sigma\in\Sigma^+}\GL(T_\sigma\otimes\C)$. It is connected, so it equals $\Hdg(T)(\C)$.
\end{proof}

\begin{lemma}\label{lem:orbit}
Let $0\neq v\in T_{\sigma_0}\otimes\C$, with $\psi(v,v)=0$ if $E$ is totally real. Then the orbit of $v$ under $\MT(H)(\C)$, acting on $H\otimes\C$, is
\[
\MT(H)(\C)\cdot v=
\begin{cases}
\{w\in T_{\sigma_0}\otimes\C:\ w\neq0,\ \psi(w,w)=0\}&\text{if $E$ is totally real},\\
(T_{\sigma_0}\otimes\C)\smallsetminus\{0\}&\text{if $E$ is CM}.
\end{cases}
\]
Its Zariski closure has dimension $n-1$, resp.\ $n$, and is stable under multiplication by $\C^\times$. Moreover, for every $\lambda\in\C^\times$ there is $g\in\MT(H)(\C)$ with $\chi(g)=\lambda$ and $gv=v$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:MTH} and Lemma~\ref{lem:eigen}(c), the image of $\MT(H)(\C)$ in $\GL(T_{\sigma_0}\otimes\C)$ is $\C^\times\cdot\SO(T_{\sigma_0}\otimes\C,\psi)$ in the totally real case, and $\C^\times\cdot\GL(T_{\sigma_0}\otimes\C)=\GL(T_{\sigma_0}\otimes\C)$ in the CM case. Here we use that in the CM case the CM type $\Sigma^+$ may be chosen to contain $\sigma_0$. The orbit in the CM case is clear. In the totally real case we have $n\ge3$, so $\SO(T_{\sigma_0}\otimes\C,\psi)$ acts transitively on nonzero isotropic vectors (Lemma~\ref{lem:witt}). The closure of the orbit is the cone $\{\psi(w,w)=0\}$, of dimension $n-1$, resp.\ the space $T_{\sigma_0}\otimes\C$, of dimension $n$. For the last assertion: given $\lambda$, choose $h\in\Hdg(T)(\C)$ acting on $T_{\sigma_0}$ by an element $h_0$ with $h_0v=\lambda^{-1}v$. In the CM case take $h_0=\lambda^{-1}$. In the totally real case $h_0\in\SO(T_{\sigma_0}\otimes\C)$ exists by Lemma~\ref{lem:witt}, because $\lambda^{-1}v$ is a nonzero isotropic vector. Then $g=\lambda(\id_{\NS}\oplus h)$ satisfies $\chi(g)=\lambda$ and $gv=v$.
\end{proof}

\section{The Mumford--Tate conjecture}\label{sec:galois}

Let $X$ be a K3 surface over $K$, or a projective hyper-K\"ahler variety over $K$. Let $H=H^2(X)$, and let $\NS$ and $T$ be as in Section~\ref{sec:K3type}. Choose a finite extension $K'\subset\Qbar$ of $K$ such that every line bundle on $X_{\Qbar}$ is defined over $K'$; such an extension exists since $\NS(X_{\Qbar})$ is finitely generated.

\begin{theorem}[Mumford--Tate conjecture]\label{thm:MTC}
For every prime $\ell$,
\[
G_\ell\bigl(H(1)\bigr)^\circ=\MT\bigl(H_\B(1)\bigr)\otimes\Q_\ell .
\]
For K3 surfaces this is due to Tankeev \cite{Ta90,Ta95} and Andr\'e \cite{An96a}. See also \cite{Mo17}, and \cite[Thm.~B]{CM}, where it is proved in the adelic form. For hyper-K\"ahler varieties with $b_2\ge4$ it is due to Andr\'e \cite{An96a}. For all projective hyper-K\"ahler varieties it is proved, in every degree, by Ito and Zou \cite[Thm.~A]{IZ26}.
\end{theorem}

Here $\MT(H_\B(1))=\Hdg(H_\B)$, because $H_\B(1)$ has weight $0$. We need the statement for $H$ itself.

\begin{lemma}\label{lem:untwist}
In the situation of Theorem~\ref{thm:MTC}, $G_\ell(H)^\circ=\MT(H_\B)\otimes\Q_\ell$ for every prime $\ell$.
\end{lemma}

\begin{proof}
We may replace $K$ by $K'$. Then $\Gamma_K$ acts on $\NS\otimes\Q_\ell\subset H_\B\otimes\Q_\ell$ through $\chi_\ell^{-1}$, where $\chi_\ell$ is the $\ell$-adic cyclotomic character. This is because $c_1(L)\in H^2_\et(X_{\Qbar},\Z_\ell(1))$ is $\Gamma_K$-invariant for line bundles $L$ defined over $K$. After replacing $K$ by a further finite extension, the decomposition $H_\B\otimes\Q_\ell=(\NS\otimes\Q_\ell)\oplus(T\otimes\Q_\ell)$ is $\Gamma_K$-stable. Indeed, $\NS\otimes\Q_\ell$ is stable, and $T\otimes\Q_\ell$ is its orthogonal complement for $\psi$. If $X$ is a K3 surface, $\psi$ is the cup product $H^2_\ell\times H^2_\ell\to H^4_\ell\cong\Q_\ell(-2)$, which is $\Gamma_K$-equivariant. If $X$ is hyper-K\"ahler of dimension $2m$, Fujiki's relation \eqref{eq:fujiki} holds in $\ell$-adic cohomology by Artin's comparison. Together with the equivariance of cup product and trace, it gives $q(\sigma u)^m=\chi_\ell(\sigma)^{-2m}q(u)^m$ for $\sigma\in\Gamma_K$. Since a nondegenerate quadratic form in $b_2\geq3$ variables is irreducible, $q(\sigma u)=\zeta(\sigma)\chi_\ell(\sigma)^{-2}q(u)$ with $\zeta(\sigma)\in\mu_m$. Then $\zeta\colon\Gamma_K\to\mu_m$ is a continuous homomorphism, hence trivial on an open subgroup, and after the corresponding finite extension $\Gamma_K$ preserves $q$ up to $\chi_\ell^{-2}$, and therefore preserves $T\otimes\Q_\ell$. For the varieties of Theorem~\ref{thm:moonen} one argues in the same way with the Lefschetz form. For $\sigma\in\Gamma_K$ write $\rho_T(\sigma)$ for its action on $T\otimes\Q_\ell$, and put $\lambda_\sigma=\chi_\ell(\sigma)^{-1}$ and $h_\sigma=\chi_\ell(\sigma)\rho_T(\sigma)$. Then $h_\sigma$ is the action of $\sigma$ on $T\otimes\Q_\ell(1)$, and $\rho_\ell(\sigma)=\lambda_\sigma(\id_{\NS}\oplus h_\sigma)$.

The morphism $\iota\colon\Gm\times\GL(T)\to\GL(H)$, $(\lambda,h)\mapsto\lambda(\id_{\NS}\oplus h)$, is a closed immersion. Let $G'\subset\Gm\times\GL(T_{\Q_\ell})$ be the Zariski closure of $\{(\lambda_\sigma,h_\sigma)\}$; then $\iota$ maps $G'$ isomorphically onto $G_\ell(H)$. The projection of $G'$ to $\Gm$ is the Zariski closure of $\chi_\ell^{-1}(\Gamma_K)$, an open subgroup of $\Z_\ell^\times$, which is $\Gm$. The projection to $\GL(T)$ is $G_\ell(T(1))$. By Theorem~\ref{thm:MTC} and Lemma~\ref{lem:T}(c), $G_\ell(T(1))^\circ=G_\ell(H(1))^\circ|_T=\Hdg(T)_{\Q_\ell}$. Images of identity components are identity components of images, so $G'^\circ\subset\Gm\times\Hdg(T)_{\Q_\ell}$ projects onto both factors. By Lemma~\ref{lem:goursat}, either $G'^\circ=\Gm\times\Hdg(T)_{\Q_\ell}$, or there are an integer $k\neq0$ and a nontrivial character $\phi\colon\Hdg(T)_{\Qbar_\ell}\to\Gm$ with $\phi(h)=\lambda^k$ for all $(\lambda,h)\in G'^\circ$.

We exclude the second case. Let $\Gamma^\circ\subset\Gamma_K$ be the open subgroup of $\sigma$ with $(\lambda_\sigma,h_\sigma)\in G'^\circ$. Since $\Hdg(T)$ is reductive and $T(1)$ is a faithful representation, the character $\phi$ occurs in some $\cT^{a,b}(T_{\Qbar_\ell})$ \cite[I, Prop.~3.1]{DMOS}. That is, there is a nonzero $w\in\cT^{a,b}(T\otimes\Qbar_\ell(1))$ with $hw=\phi(h)w$ for $h\in\Hdg(T)$. By the Chebotarev density theorem, $\Gamma^\circ$ contains Frobenius elements $\sigma=\mathrm{Frob}_v$ at places $v$ of good reduction for $X$, not dividing $\ell$. For such $\sigma$, $\phi(h_\sigma)$ is an eigenvalue of $\mathrm{Frob}_v$ on $\cT^{a,b}(H^2_\et(X_{\Qbar},\Q_\ell(1)))\otimes\Qbar_\ell$. By Deligne's purity theorem \cite{De74}, it is an algebraic number all of whose complex absolute values equal $1$. On the other hand $\phi(h_\sigma)=\lambda_\sigma^k=\chi_\ell(\mathrm{Frob}_v)^{-k}=q_v^{\mp k}$, where $q_v$ is the cardinality of the residue field. This is a contradiction, since $k\neq0$. Hence $G'^\circ=\Gm\times\Hdg(T)_{\Q_\ell}$, and $G_\ell(H)^\circ=\iota(G'^\circ)=\MT(H_\B)_{\Q_\ell}$ by Proposition~\ref{prop:MTH}.
\end{proof}

\begin{remark}
For K3 surfaces, Ito and Zou state the Mumford--Tate conjecture for the total cohomology $H^*(X)=\Q\oplus H^2\oplus\Q(-2)$, untwisted \cite[Thm.~A]{IZ26}, which also gives Lemma~\ref{lem:untwist}. We have included the argument because it only uses the classical form of the conjecture. When $E$ is totally real, $\Hdg(T)$ is semisimple and the second case of Lemma~\ref{lem:goursat} cannot occur for trivial reasons; purity is only needed when $E$ is CM.
\end{remark}

\section{Relations among periods of K3 surfaces}\label{sec:relations}

In this section $X$ is a K3 surface over $K$. We use the notation of Sections~\ref{sec:K3type} and~\ref{sec:galois} with $H_\B=H^2(X(\C),\Q)$, $\psi=\psi_\B$ the cup product pairing, $H_\dR=H^2_\dR(X/K)$, and $\Pi=\Pi_X$. The cup product on $H^2_\dR$ followed by the trace gives a nondegenerate symmetric $K$-bilinear form $\psi_\dR$ on $H_\dR$. Write $\Psi_\B$ and $\Psi_\dR$ for the Gram matrices in the chosen bases.

\subsection{Divisors and the cup product}
Let $L_1,\dots,L_\rho$ be line bundles on $X_{K'}$ whose Chern classes form a basis of $\NS=\NS(X)\subset H_\B$. Put $\ell_j^\B=c_1^\B(L_j)\in H_\B$ and $\ell_j^\dR=c_1^\dR(L_j)\in H_\dR\otimes_KK'$, let $\NS_\dR\subset H_\dR\otimes_KK'$ be the $K'$-span of the $\ell^\dR_j$, and let $T_\dR=\NS_\dR^\perp$ with respect to $\psi_\dR$.

\begin{lemma}\label{lem:R12}
\begin{enumerate}
\item[(R1)] $\Pi\,\ell^\dR_j=2\pi i\,\ell^\B_j$ for $j=1,\dots,\rho$.
\item[(R2)] $\psi_\B(\Pi x,\Pi y)=(2\pi i)^2\psi_\dR(x,y)$ for all $x,y\in H_\dR\otimes\C$, i.e.\ $\Pi^t\Psi_\B\Pi=(2\pi i)^2\Psi_\dR$.
\item[(c)] $\psi_\dR|_{\NS_\dR}$ is nondegenerate, $\dim_{K'}\NS_\dR=\rho$, $H_\dR\otimes K'=\NS_\dR\oplus T_\dR$, $\Pi(\NS_\dR\otimes\C)=\NS\otimes\C$, and $\Pi(T_\dR\otimes\C)=T\otimes\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(R1) is (C3) for $p=1$. For (R2), (C1) and (C4) give, for $x,y\in H_\dR\otimes\C$,
\[
\psi_\B(\Pi x,\Pi y)=\tr_\B(\Pi x\cup\Pi y)=\tr_\B(\varpi(x\cup y))=(2\pi i)^2\tr_\dR(x\cup y)=(2\pi i)^2\psi_\dR(x,y).
\]
(c) By (R1) and (R2), $\psi_\dR(\ell^\dR_i,\ell^\dR_j)=\psi_\B(\ell^\B_i,\ell^\B_j)$ is the intersection number $(L_i\cdot L_j)$. The Gram matrix of the $\ell^\dR_j$ is therefore nondegenerate by the Hodge index theorem. Hence the $\ell^\dR_j$ are linearly independent, and $\psi_\dR|_{\NS_\dR}$ is nondegenerate, so $H_\dR\otimes K'=\NS_\dR\oplus T_\dR$. By (R1), $\Pi(\NS_\dR\otimes\C)=\NS\otimes\C$. By (R2), $\Pi$ carries orthogonal complements to orthogonal complements.
\end{proof}

\subsection{Hodge endomorphisms}
For $\alpha\in E$ let $\alpha_\B\in\End(H_\B)$ be $\alpha$ on $T$ and $0$ on $\NS$. It is a Hodge tensor in $\cT^{1,1}(H_\B)$.

\begin{proposition}\label{prop:Edr}
For every $\alpha\in E$ there is a unique $\alpha_\dR\in\End(H_\dR)\otimes_K\Qbar$ with $\Pi\,\alpha_\dR=\alpha_\B\,\Pi$. The map $\alpha\mapsto\alpha_\dR$ is an injective homomorphism of $\Q$-algebras (sending $1$ to the projector onto $T_\dR$ along $\NS_\dR$). Moreover $\alpha_\dR$ vanishes on $\NS_\dR$, preserves $T_\dR\otimes\Qbar$, and $\psi_\dR(\alpha_\dR x,y)=\psi_\dR(x,\alpha^\ast_\dR y)$.
\end{proposition}

\begin{proof}
Every Hodge tensor of $H^2(X)$ is motivated. The Kuga--Satake construction \cite{KS67} attaches to $X$ an abelian variety $A$ and an embedding of $H^2_\B(X)$ into a Tate twist of $\End(H^1_\B(A))$ that is compatible with Hodge structures; Deligne \cite{De72} showed that this correspondence is absolutely Hodge. Andr\'e \cite[\S\S1, 6]{An96a} showed that it is motivated and defined over a finite extension of $K$, so that the motive $h^2(X)$ lies in the Tannakian category of motivated motives generated by abelian varieties. Andr\'e's theorem that Hodge classes on abelian varieties are motivated \cite[Thm.~0.6.2]{An96b} then shows that every Hodge class in the tensor algebra of $H^2(X)$ is motivated, hence absolutely Hodge. By \cite[I, Prop.~2.9]{DMOS} it is de Rham--Betti; see also \cite[Thm.~6.1]{KSV}. Applied to $\alpha_\B\in\cT^{1,1}(H_\B)$, whose period transform is $f\mapsto\Pi f\Pi^{-1}$, this gives $\alpha_\dR=\Pi^{-1}\alpha_\B\Pi\in\End(H_\dR)\otimes\Qbar$. Uniqueness is clear since $\Pi$ is invertible. The remaining properties hold for $\alpha\mapsto\alpha_\B$, and they transfer by conjugation with $\Pi$, using (R1), (R2) and Lemma~\ref{lem:R12}(c).
\end{proof}

The endomorphisms $\alpha_\dR$ commute and are semisimple with eigenvalues $\sigma(\alpha)\in\Qbar$, because $\Pi$ conjugates them to $\alpha_\B$. Hence
\[
T_\dR\otimes_{K'}\Qbar=\bigoplus_{\sigma\in\Sigma}T_{\dR,\sigma},\qquad T_{\dR,\sigma}=\{x:\ \alpha_\dR x=\sigma(\alpha)x\ \text{for all } \alpha\in E\},
\]
and $\Pi(T_{\dR,\sigma}\otimes\C)=T_\sigma\otimes\C$.

\begin{lemma}\label{lem:omega}
$H^0(X,\Omega^2_{X/K})=F^2H_\dR$ is contained in $T_{\dR,\sigma_0}$, where $\sigma_0$ is as in Lemma~\ref{lem:eigen}(b). For $0\neq\omega\in F^2H_\dR$, $\Pi\omega$ is a nonzero vector of $T_{\sigma_0}\otimes\C$ with $\psi_\B(\Pi\omega,\Pi\omega)=0$.
\end{lemma}

\begin{proof}
By (C2), $\Pi(F^2H_\dR\otimes\C)=H^{2,0}\subset T_{\sigma_0}\otimes\C$ by Lemma~\ref{lem:eigen}(b). Hence $F^2H_\dR\subset\Pi^{-1}(T_{\sigma_0}\otimes\C)\cap(H_\dR\otimes_K\Qbar)=(T_{\dR,\sigma_0}\otimes\C)\cap(H_\dR\otimes_K\Qbar)=T_{\dR,\sigma_0}$. Isotropy follows from Lemma~\ref{lem:eigen}(b).
\end{proof}

\subsection{Determinants}
Assume that $E$ is totally real. For each $\sigma\in\Sigma$ fix $\Qbar$-bases of $T_{\dR,\sigma}$ and of $T_\sigma$, and let $\iota_\sigma\colon\Qbar^n\to H_\dR\otimes\Qbar$ be the inclusion of $T_{\dR,\sigma}$ in its basis. Let $\pi_\sigma\colon H_\B\otimes\Qbar\to\Qbar^n$ be the projection onto $T_\sigma$, along $\NS\otimes\Qbar$ and the $T_\tau$ with $\tau\ne\sigma$, followed by the coordinate map. For an $N\times N$ matrix $x$ put
\[
D_\sigma(x)=\det(\pi_\sigma\circ x\circ\iota_\sigma),
\]
a homogeneous polynomial of degree $n$ in the entries of $x$ with coefficients in $\Qbar$. If $x$ maps $T_{\dR,\sigma}$ into $T_\sigma$, then $D_\sigma(x)$ is the determinant of $x|_{T_{\dR,\sigma}}$ in the chosen bases.

\begin{lemma}\label{lem:R4}
For every $\sigma\in\Sigma$, $a_\sigma:=(2\pi i)^{-n}D_\sigma(\Pi)$ is a nonzero algebraic number.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:eigen}(a) and its de Rham analogue (transported by $\Pi$ using (R2)), $\psi_\B|_{T_\sigma}$ and $\psi_\dR|_{T_{\dR,\sigma}}$ are nondegenerate. Let $G_{\B,\sigma}$ and $G_{\dR,\sigma}$ be their Gram matrices in the chosen bases; their entries are algebraic. Let $A$ be the matrix of $\Pi|_{T_{\dR,\sigma}}\colon T_{\dR,\sigma}\otimes\C\to T_\sigma\otimes\C$. Then (R2) gives $A^tG_{\B,\sigma}A=(2\pi i)^2G_{\dR,\sigma}$. Taking determinants, $a_\sigma^2=\det G_{\dR,\sigma}/\det G_{\B,\sigma}\in\Qbar^\times$.
\end{proof}

\subsection{The scheme of relations}
Consider the $\Qbar$-algebra
\[
R=\Qbar[x_{ij},y]_{1\le i,j\le 22}\bigl[\det(x)^{-1},y^{-1}\bigr],\qquad\Spec R=\GL_{22,\Qbar}\times\Gm .
\]
Fix a $\Q$-basis $\alpha_1,\dots,\alpha_e$ of $E$.

\begin{definition}\label{def:YX}
Let $\cI_X\subset R$ be the ideal generated by the entries of
\begin{enumerate}
\item[(R1)] $x\,\ell^\dR_j-y\,\ell^\B_j$, for $1\le j\le\rho$;
\item[(R2)] $x^t\Psi_\B x-y^2\Psi_\dR$;
\item[(R3)] $x\,(\alpha_k)_\dR-(\alpha_k)_\B\,x$, for $1\le k\le e$;
\item[(R4)] if $E$ is totally real: $D_\sigma(x)-a_\sigma y^n$, for $\sigma\in\Sigma$.
\end{enumerate}
Let $Y_X=\Spec R/\cI_X$. Let $S_X\subset\GL(H_\B)_{\Qbar}\times\Gm$ be the closed subgroup scheme whose points with values in a $\Qbar$-algebra $A$ are the pairs $(g,\lambda)$ such that $g\ell^\B_j=\lambda\ell^\B_j$ for all $j$, $\psi_\B(gu,gu')=\lambda^2\psi_\B(u,u')$ for all $u,u'\in H_\B\otimes A$, $g$ commutes with all $(\alpha_k)_\B$, and, if $E$ is totally real, $\det(g|_{T_\sigma\otimes A})=\lambda^n$ for all $\sigma$. The last condition makes sense because the other conditions imply that $g$ preserves each $T_\sigma\otimes A$; see the proof below.
\end{definition}

\begin{proposition}\label{prop:YX}
\begin{enumerate}
\item[(a)] $(\Pi,2\pi i)\in Y_X(\C)$.
\item[(b)] The morphism $j\colon\MT(H_\B)_{\Qbar}\to\GL(H_\B)_{\Qbar}\times\Gm$, $g\mapsto(g,\chi(g))$, is an isomorphism onto $S_X$. In particular $S_X$ is smooth and connected of dimension $1+d(E,n)$.
\item[(c)] $S_X$ acts on $Y_X$ by $(g,\lambda)\cdot(x,y)=(gx,\lambda y)$. For every $\Qbar$-algebra $A$ and all $p,p'\in Y_X(A)$ there is a unique $s\in S_X(A)$ with $s\cdot p=p'$, and $Y_X(\Qbar)\neq\emptyset$. Consequently $Y_X\cong S_X\cong\MT(H_\B)_{\Qbar}$. The scheme $Y_X$ is smooth and integral of dimension $1+d(E,n)$, and $\cI_X$ is a prime ideal.
\item[(d)] $Y_X(\C)=\{(g\Pi,\chi(g)\,2\pi i):\ g\in\MT(H_\B)(\C)\}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is Lemma~\ref{lem:R12} (R1), (R2), Proposition~\ref{prop:Edr}, and the definition of $a_\sigma$ in Lemma~\ref{lem:R4}.

We first record a consequence of the relations. Let $A$ be a $\Qbar$-algebra and $(x,y)\in Y_X(A)$. By (R1) and $y\in A^\times$, $x$ maps $\NS_\dR\otimes A$ onto $\NS\otimes A$. By (R2), for $u\in T_\dR\otimes A$ and $l\in\NS_\dR\otimes A$ we have $\psi_\B(xu,xl)=y^2\psi_\dR(u,l)=0$, so $x(T_\dR\otimes A)\subset(\NS\otimes A)^\perp=T\otimes A$. Since $x$ is an isomorphism and $H_\dR\otimes A=(\NS_\dR\oplus T_\dR)\otimes A$, $H_\B\otimes A=(\NS\oplus T)\otimes A$, we get $x(T_\dR\otimes A)=T\otimes A$: the projection of $x(T_\dR\otimes A)$ to $T\otimes A$ along $\NS\otimes A$ is surjective and restricts to the identity on $x(T_\dR\otimes A)$. By (R3), $x$ intertwines the $E$-actions. The projectors onto the eigenspaces are polynomials with $\Qbar$-coefficients in the $\alpha_k$, so $x(T_{\dR,\sigma}\otimes A)=T_\sigma\otimes A$. In the same way, an element $(g,\lambda)\in S_X(A)$ preserves $\NS\otimes A$, $T\otimes A$ and every $T_\sigma\otimes A$.

(c) Let $(g,\lambda)\in S_X(A)$ and $(x,y)\in Y_X(A)$. Then
\begin{align*}
gx\,\ell^\dR_j&=g(y\ell^\B_j)=\lambda y\,\ell^\B_j,\\
(gx)^t\Psi_\B(gx)&=x^t(\lambda^2\Psi_\B)x=(\lambda y)^2\Psi_\dR,\\
gx\,\alpha_\dR&=g\,\alpha_\B\,x=\alpha_\B\,gx,\\
D_\sigma(gx)&=\det(g|_{T_\sigma})\,D_\sigma(x)=\lambda^na_\sigma y^n,
\end{align*}
so $(gx,\lambda y)\in Y_X(A)$. Conversely, let $(x,y),(x',y')\in Y_X(A)$ and put $g=x'x^{-1}$ and $\lambda=y'/y$. Then $g\ell^\B_j=x'(y^{-1}\ell^\dR_j)=\lambda\ell^\B_j$. Next, $g^t\Psi_\B g=x^{-t}(y'^2\Psi_\dR)x^{-1}=\lambda^2x^{-t}(y^2\Psi_\dR)x^{-1}=\lambda^2\Psi_\B$. Also $g$ commutes with every $\alpha_\B$, and $\det(g|_{T_\sigma})=D_\sigma(x')/D_\sigma(x)=\lambda^n$, using multiplicativity of determinants in the fixed bases. Hence $(g,\lambda)\in S_X(A)$, and it is the unique element carrying $(x,y)$ to $(x',y')$. By (a), $Y_X(\C)\neq\emptyset$, so $\cI_X\neq R$, and by the Nullstellensatz $Y_X(\Qbar)\ne\emptyset$. For $p_0\in Y_X(\Qbar)$, the map $s\mapsto s\cdot p_0$ is therefore an isomorphism of functors $S_X\to Y_X$, hence of schemes. Given (b), $Y_X\cong\MT(H_\B)_{\Qbar}$ is smooth, connected and therefore integral, so $\cI_X$ is prime.

(b) First, $S_X(\C)=j(\MT(H_\B)(\C))$. Let $(g,\lambda)\in S_X(\C)$. By the preliminary remark, $g$ preserves $\NS$ and $T$ and acts on $\NS$ by $\lambda$. The automorphism $h=\lambda^{-1}g|_T$ commutes with $E$ and is a $\psi_\B$-isometry. If $E$ is totally real, $\det(h|_{T_\sigma})=1$ for all $\sigma$. By Lemma~\ref{lem:eigen}(c), $h\in\Hdg(T)(\C)$, so $g=\lambda(\id_{\NS}\oplus h)\in\MT(H_\B)(\C)$ and $\lambda=\chi(g)$ by Proposition~\ref{prop:MTH}. Conversely, if $g=\lambda(\id_{\NS}\oplus h)$ with $h\in\Hdg(T)(\C)$, then $(g,\lambda)$ satisfies the defining conditions of $S_X$, by Lemma~\ref{lem:eigen}(c). The morphism $j$ is a closed immersion, since its composite with the first projection is the closed immersion $\MT(H_\B)_{\Qbar}\subset\GL(H_\B)_{\Qbar}$. Since $\MT(H_\B)_{\Qbar}$ is reduced and $j$ maps its complex points into $S_X$, $j$ factors through $S_X$. Its image is a closed subscheme of $S_X$ containing all complex points. By Cartier's theorem \cite[Thm.~3.23]{Mi17}, the group scheme $S_X$ of finite type over the field $\Qbar$ of characteristic zero is smooth, in particular reduced. Hence $j\colon\MT(H_\B)_{\Qbar}\to S_X$ is an isomorphism. The dimension is given by Proposition~\ref{prop:MTH}(b).

(d) By (c), $Y_X(\C)=S_X(\C)\cdot(\Pi,2\pi i)$, and $S_X(\C)=j(\MT(H_\B)(\C))$ by (b).
\end{proof}

\section{Proofs of Theorems A and B}\label{sec:proofsAB}

\begin{theorem}[Theorem~B]\label{thm:B}
Let $X$ be a K3 surface over $K$. The ideal of $R$ consisting of the functions vanishing at $(\Pi_X,2\pi i)$ is $\cI_X$. In other words, every algebraic relation over $\Qbar$ among the periods of $X$ and $2\pi i$ is a consequence of (R1)--(R4).
\end{theorem}

\begin{proof}
Write $\cI(\Pi_X,2\pi i)$ for the ideal in question. By Proposition~\ref{prop:YX}(a), $\cI_X\subset\cI(\Pi_X,2\pi i)$. Conversely, let $f\in\cI(\Pi_X,2\pi i)$, and write $f=F\cdot\det(x)^{-a}y^{-b}$ with $F\in\Qbar[x_{ij},y]$ and $a,b\ge0$. Choose an index $i_0$ such that the $i_0$-th coordinate of $\ell^\B_1$ is nonzero, and let
\[
\lambda_0(x)=\frac{(x\,\ell^\dR_1)_{i_0}}{(\ell^\B_1)_{i_0}},
\]
a linear form in $x$ with coefficients in $\Qbar$. By (R1), $\lambda_0(\Pi_X)=2\pi i$, and $\lambda_0(x)=y$ on $Y_X$. The polynomial $F(x,\lambda_0(x))\in\Qbar[x_{ij}]$ vanishes at $\Pi_X$.

By Lemma~\ref{lem:untwist}, the Mumford--Tate conjecture holds for $H^2(X)$ at $\ell=2$, so the group $G_H$ of Theorem~\ref{thm:orbit} is $\MT(H_\B)$ by Lemma~\ref{lem:descent}. By Theorem~\ref{thm:orbit}(b), $F(g\Pi_X,\lambda_0(g\Pi_X))=0$ for all $g\in\MT(H_\B)(\C)$. Now $\lambda_0(g\Pi_X)=(g\,2\pi i\,\ell^\B_1)_{i_0}/(\ell^\B_1)_{i_0}=\chi(g)\,2\pi i$ by Proposition~\ref{prop:MTH}(a). Hence $F$ vanishes on $\{(g\Pi_X,\chi(g)2\pi i)\}=Y_X(\C)$ (Proposition~\ref{prop:YX}(d)). By the Nullstellensatz, $F$ lies in the radical of $\cI_X$, which is $\cI_X$ since $\cI_X$ is prime (Proposition~\ref{prop:YX}(c)). Hence $f\in\cI_X$.
\end{proof}

\begin{theorem}[Theorem~A]\label{thm:A}
Let $X$ be a K3 surface over $K$. Then $H^2(X)$ has property (AH), and
\[
Z(\Pi_X)=P_{H^2(X)}=\mathrm{pr}(Y_X)=\MT(X)(\C)\cdot\Pi_X ,
\]
where $\mathrm{pr}\colon\GL_{22}\times\Gm\to\GL_{22}$ is the projection. In particular, $Z(\Pi_X)$ is a smooth, geometrically irreducible $\Qbar$-variety which is a torsor under $\MT(X)_{\Qbar}$, and
\[
\trdeg_\Q\Qbar(\Pi_X)=\dim\MT(X)=1+d(E,n).
\]
\end{theorem}

\begin{proof}
Property (AH) was shown in the proof of Proposition~\ref{prop:Edr}. By Lemma~\ref{lem:untwist} and Theorem~\ref{thm:criterion}, $Z(\Pi_X)=P_{H^2(X)}$ and $\trdeg_\Q\Qbar(\Pi_X)=\dim\MT(X)$. By Proposition~\ref{prop:torsor}(a) and Proposition~\ref{prop:YX}(d), both $P_{H^2(X)}(\C)$ and $\mathrm{pr}(Y_X(\C))$ equal $\MT(X)(\C)\cdot\Pi_X$. The value of $\dim\MT(X)$ is Proposition~\ref{prop:MTH}(b). Alternatively, the theorem follows from Theorem~\ref{thm:B} and Lemma~\ref{lem:closure}(d), applied to $\mathrm{pr}$; note that $\mathrm{pr}|_{Y_X}$ is a closed immersion, its inverse being $x\mapsto(x,\lambda_0(x))$.
\end{proof}

\begin{remark}\label{rem:EQ}
If $E(X)=\Q$, then (R3) is empty, and the proof of Theorem~\ref{thm:B} uses neither the Kuga--Satake construction nor the theory of absolute Hodge classes. The only inputs are then the classical compatibilities (C1)--(C4), the Mumford--Tate conjecture, Theorem~\ref{thm:orbit} and Zarhin's theorem.
\end{remark}

\begin{remark}\label{rem:allperiods}
The field $\Qbar(\Pi_X)$ contains $2\pi i=\lambda_0(\Pi_X)$. The period isomorphisms of $H^0(X)$ and $H^4(X)$ are $1$ and $(2\pi i)^2$ times matrices with algebraic entries, by (C3). Hence $\Qbar(\Pi_X)$ is the field generated over $\Qbar$ by all periods of $X$ in all degrees.
\end{remark}

\section{Consequences}\label{sec:consequences}

\subsection{The periods of the holomorphic 2-form}
\begin{theorem}[Theorem~C]\label{thm:C}
Let $X$ be a K3 surface over $K$. Let $0\ne\omega\in H^0(X,\Omega^2_{X/K})$, let $v=\Pi_X\omega\in H_\B\otimes\C$ be the vector of its periods, and put $\Lambda_\omega=\{\int_\gamma\omega:\gamma\in H_2(X(\C),\Z)\}$.
\begin{enumerate}
\item[(1)] The $\Qbar$-Zariski closure $Z(v)\subset H_\B\otimes\C$ of $v$ is the isotropic cone $\{w\in T_{\sigma_0}\otimes\C:\psi(w,w)=0\}$ if $E$ is totally real, and the linear space $T_{\sigma_0}\otimes\C$ if $E$ is CM.
\item[(2)] $\dim_{\Qbar}\Qbar\Lambda_\omega=n$, and $\trdeg_\Q\Qbar(\Lambda_\omega)=n-1$, resp.\ $n$. The field generated over $\Qbar$ by the ratios of elements of $\Lambda_\omega\smallsetminus\{0\}$ has transcendence degree $n-2$, resp.\ $n-1$.
\item[(3)] $2\pi i$ is transcendental over $\Qbar(\Lambda_\omega)$.
\item[(4)] If $F\in\Qbar[w_1,\dots,w_{22}]$ is homogeneous of positive degree, then $F(v)$ is either $0$ or transcendental. In particular every nonzero element of $\Qbar\Lambda_\omega$ is transcendental.
\item[(5)] All ratios of nonzero periods of $\omega$ are algebraic if and only if $E$ is CM and $n=1$. This holds if and only if $\MT(X)$ is commutative.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) The map $x\mapsto x\omega$ is linear with coefficients in $K$. By Lemma~\ref{lem:closure}(d) and Theorem~\ref{thm:A}, $Z(v)$ is the Zariski closure of $\MT(X)(\C)\cdot v$. By Lemma~\ref{lem:omega}, $v$ is a nonzero isotropic vector in $T_{\sigma_0}\otimes\C$, and Lemma~\ref{lem:orbit} identifies the closure of its orbit.

(2) The $\Qbar$-linear relations among the coordinates of $v$ are the linear forms vanishing on $Z(v)$. The isotropic vectors of a nondegenerate quadratic space of dimension $\ge2$ span it. Hence in both cases the linear span of $Z(v)$ is $T_{\sigma_0}\otimes\C$, of dimension $n$, and the space of relations has dimension $22-n$. If the basis $(\gamma_i)$ is a $\Z$-basis of $H_2(X(\C),\Z)$, the coordinates of $v$ are the periods $\int_{\gamma_i}\omega$; they span $\Qbar\Lambda_\omega$, which therefore has dimension $n$. The transcendence degree of $\Qbar(\Lambda_\omega)=\Qbar(v)$ is $\dim Z(v)$ by Lemma~\ref{lem:closure}, i.e.\ $n-1$ resp.\ $n$. Since $Z(v)$ is stable under $\C^\times$ (Lemma~\ref{lem:orbit}), its ideal is homogeneous. Let $v_1$ be a nonzero coordinate of $v$. The field generated by the ratios $v_i/v_1$ is then the function field of the projectivization $\PP(Z(v))$, which has dimension $\dim Z(v)-1$.

(3) Consider the morphism $\GL_{22}\times\Gm\to(H_\B\otimes\C)\times\Gm$, $(x,y)\mapsto(x\omega,y)$. By Lemma~\ref{lem:closure}(d) and Theorem~\ref{thm:B}, the $\Qbar$-closure of $(v,2\pi i)$ is the closure of $\{(gv,\chi(g)2\pi i):g\in\MT(X)(\C)\}$. By the last assertion of Lemma~\ref{lem:orbit}, this set contains $\{v\}\times\C^\times$. If $2\pi i$ were algebraic over $\Qbar(v)$, there would be $F\in\Qbar[w,y]$ with $F(v,2\pi i)=0$ such that $F(v,y)\in\C[y]$ is not the zero polynomial. But $F$ vanishes on the closure, so $F(v,y)=0$ for all $y\in\C^\times$, a contradiction.

(4) If $F(v)=a\in\Qbar^\times$, then $F-a$ vanishes on $Z(v)\ni tv$ for all $t\in\C^\times$, so $t^{\deg F}a=a$ for all $t$, which is absurd.

(5) By (2), all ratios are algebraic if and only if $\dim Z(v)=1$. This means $n=2$ in the totally real case, which is excluded by Theorem~\ref{thm:zarhin}(c), or $n=1$ in the CM case. By Theorem~\ref{thm:zarhin}(b), $\Hdg(T)$, and hence $\MT(X)$, is commutative exactly in the CM case with $n=1$.
\end{proof}

\begin{remark}
Assertion (5) is due to Tretkoff \cite{Tr}, and (2)--(4) refine it. For instance, if $E(X)=\Q$, the $22$ periods of $\omega$ satisfy exactly $\rho$ independent $\Qbar$-linear relations, coming from $\NS(X)$, and one quadratic relation, the Riemann relation $\psi(v,v)=0$. They generate a field of transcendence degree $21-\rho$ over $\Qbar$.
\end{remark}

\subsection{De Rham--Betti classes}
Let $r\ge1$. By (C1), $\varpi_{X^r}$ is the tensor product of copies of $\varpi_X$ on $H^*(X)=H^0\oplus H^2\oplus H^4$. The group $\MT(X)$ acts on $H^*_\B(X)$ trivially on $H^0$, through its given action on $H^2$, and by $\chi^2$ on $H^4$. This action is compatible with cup products: indeed $H^4_\B$ is spanned by $(\ell^\B_1)^2$, on which $g$ acts by $\chi(g)^2$. By the K\"unneth formula, $\MT(X)$ acts on $H^*_\B(X^r)$; we write $\rho_r$ for this action. Since $H^*(X^r)$ lies in the Tannakian category generated by $H^2(X)$, $\rho_r(\MT(X))=\MT(H^*_\B(X^r))$.

\begin{theorem}[Theorem~D]\label{thm:D}
Let $X$ be a K3 surface over $K$, let $r\ge1$ and $j,k\in\Z$, and let $t\in H^j_\B(X^r)\otimes\Qbar$. Assume that $(2\pi i)^kt=\varpi_{X^r}(s)$ for some $s\in H^j_\dR(X^r)\otimes_K\Qbar$. Then $t$ is a $\Qbar$-linear combination of rational Hodge classes of type $(k,k)$ in $H^j_\B(X^r)$. In particular $t=0$ unless $j=2k$, and $t$ is a $\Qbar$-linear combination of motivated cycles.
\end{theorem}

\begin{proof}
On $H^0$, $H^2$ and $H^4$, the period isomorphism of $X$ is given by $1$, by $\Pi_X$, and by $(2\pi i)^2$ times a fixed algebraic matrix, respectively. Hence there is a matrix $M(x,y)$ with entries in $\Qbar[x_{ij},y]$ such that $M(\Pi_X,2\pi i)$ is the matrix of $\varpi_{X^r}$ on $H^j$. For $g\in\MT(X)(\C)$ we have $M(g\Pi_X,\chi(g)2\pi i)=\rho_r(g)\,M(\Pi_X,2\pi i)$, since both sides are tensor products of the corresponding identities in degrees $0,2,4$. The entries of $M(x,y)s-y^kt$ lie in $\Qbar[x_{ij},y]$ and vanish at $(\Pi_X,2\pi i)$. By Theorem~\ref{thm:B} and Proposition~\ref{prop:YX}(d), they vanish at $(g\Pi_X,\chi(g)2\pi i)$ for all $g\in\MT(X)(\C)$. This gives
\[
\rho_r(g)\bigl((2\pi i)^kt\bigr)=(\chi(g)2\pi i)^kt,\qquad\text{i.e.}\qquad\rho_r(g)t=\chi(g)^kt\quad\text{for all } g\in\MT(X)(\C).
\]
Let $W\subset H^j_\B(X^r)$ be the $\Q$-subspace of vectors $u$ with $\rho_r(g)u=\chi(g)^ku$ for all $g\in\MT(X)$. The eigenspace of an algebraic group over $\Q$ for a character defined over $\Q$ is defined over $\Q$, so the corresponding subspace of $H^j_\B(X^r)\otimes\Qbar$ is $W\otimes\Qbar$, and $t\in W\otimes\Qbar$. We claim that $W$ is the space of rational classes of type $(k,k)$. For $z\in\C^\times$, $h(z)$ acts on $H^{p,q}$ by $z^{-p}\bar z^{-q}$, and $\chi(h(z))=z^{-1}\bar z^{-1}$ because $\NS$ has type $(1,1)$. Hence every $u\in W$ is of type $(k,k)$. Conversely, the subgroup of $\MT(X)$ acting on a rational $(k,k)$-class $u$ through $\chi^k$ is defined over $\Q$ and contains $h(\C^\times)$, so it is all of $\MT(X)$. Finally, Hodge classes on $X^r$ are motivated by the argument in the proof of Proposition~\ref{prop:Edr}, since $h(X^r)$ is an abelian motive.
\end{proof}

\begin{corollary}\label{cor:HC}
Let $X$ be a K3 surface over $K$. Grothendieck's period conjecture for $X$, in the form \cite[Conj.~1.1(2)]{Ka} (the closure of the period point equals the torsor of motivated periods, and motivated classes on powers of $X$ are algebraic), is equivalent to the Hodge conjecture for $X^r$ for all $r\ge1$. In particular the Hodge conjecture for the powers of $X$ implies Grothendieck's period conjecture for $X$.
\end{corollary}

\begin{proof}
By the proof of Proposition~\ref{prop:Edr}, the motivated classes on $X^r$ are exactly the Hodge classes. Hence the torsor of motivated periods of $h(X)$ coincides with $P_{H^2(X)}$, after adjoining the periods $1$ and $(2\pi i)^2$ of $H^0$ and $H^4$, which are determined by the entries of $\Pi_X$ (Remark~\ref{rem:allperiods}). By Theorem~\ref{thm:A}, the first condition of \cite[Conj.~1.1(2)]{Ka} holds. The second condition is the Hodge conjecture for all $X^r$.
\end{proof}

\subsection{Examples and consistency checks}
\begin{example}[Possible values]
For a K3 surface over a number field, $e\,n=22-\rho$, with $n\ge3$ when $E$ is totally real. The following table lists the values given by Theorems~\ref{thm:A} and~\ref{thm:C} for some admissible triples $(\rho,e,n)$; we do not discuss which of them occur.
\begin{center}
\begin{tabular}{cccc|ccc}
$\rho$ & $E$ & $e$ & $n$ & $\trdeg\Qbar(\Pi_X)$ & $\trdeg\Qbar(\Lambda_\omega)$ & ratios\\\hline
$1$ & real & $1$ & $21$ & $211$ & $20$ & $19$\\
$1$ & real & $3$ & $7$ & $64$ & $6$ & $5$\\
$1$ & real & $7$ & $3$ & $22$ & $2$ & $1$\\
$17$ & real & $1$ & $5$ & $11$ & $4$ & $3$\\
$18$ & real & $1$ & $4$ & $7$ & $3$ & $2$\\
$18$ & CM & $2$ & $2$ & $5$ & $2$ & $1$\\
$18$ & CM & $4$ & $1$ & $3$ & $1$ & $0$\\
$19$ & real & $1$ & $3$ & $4$ & $2$ & $1$\\
$20$ & CM & $2$ & $1$ & $2$ & $1$ & $0$
\end{tabular}
\end{center}
For $\rho=1$ the dimension $21$ is odd, so $E$ is totally real of degree $1$, $3$ or $7$. K3 surfaces over $\Q$ with geometric Picard number one exist; see \cite{vL07} for explicit examples.
\end{example}

\begin{example}[$\rho=20$]
If $\rho=20$, then $E$ is an imaginary quadratic field and $\trdeg\Qbar(\Pi_X)=2$. This agrees with the results of \cite{KSV,Ka} and with Chudnovsky's theorem \cite{Ch84}. Indeed, by Shioda and Inose \cite{SI77}, $T(X)$ is Hodge isometric to $T(E_1\times E_2)$ for isogenous elliptic curves with complex multiplication by $E$, through algebraic correspondences defined over $\Qbar$. For such curves, $\pi$ and the period generate a field of transcendence degree $2$.
\end{example}

\begin{example}[$\rho=19$]
If $\rho=19$, then $T(X)$ has dimension $3$, so $E=\Q$, $n=3$ and $\trdeg\Qbar(\Pi_X)=4$. By Morrison \cite{Mor84}, $X$ has a Shioda--Inose structure, and $T(X)$ is Hodge isometric to $T(E\times E')$ for isogenous elliptic curves without complex multiplication. In turn, $T(E\times E')_\Q\cong\mathrm{Sym}^2H^1(E)$ up to Tate twist. The periods of $T(X)$ are therefore, up to algebraic factors and powers of $2\pi i$, the quadratic monomials in the periods $\omega_1,\omega_2$ and quasi-periods $\eta_1,\eta_2$ of $E$. These four numbers are algebraically independent by \cite{OA26}, and the quadratic monomials in four independent variables generate a field of transcendence degree $4$, in agreement with Theorem~\ref{thm:A}. Similarly, Theorem~\ref{thm:C}(2) predicts transcendence degree $2$ for the periods of $\omega$ and $1$ for their ratios. This matches the fact that the periods of $\omega$ are spanned by $\omega_1^2,\omega_1\omega_2,\omega_2^2$, and that $\omega_2/\omega_1$ is transcendental.
\end{example}

\begin{example}[Kummer surfaces]
Let $A$ be an abelian surface over $K$ with $\End(A_{\Qbar})=\Z$, and let $X=\mathrm{Km}(A)$. Then $\rho(X)=17$ and $T(X)_\Q\cong T(A)_\Q$ up to scaling of the form, with $E=\Q$ and $n=5$, so $\trdeg\Qbar(\Pi_X)=11$. On the other hand, $\MT(H^1(A))=\mathrm{GSp}_4$ has dimension $11$, the Mumford--Tate conjecture holds for $A$ by a theorem of Serre (see \cite{Pi98}), and Theorem~\ref{thm:criterion} gives transcendence degree $11$ for the periods of $H^1(A)$. The two fields are algebraic over each other, since the periods of $H^2(A)=\wedge^2H^1(A)$ are quadratic in those of $H^1(A)$ and $\mathrm{GSp}_4\to\mathrm{GSp}_4/\{\pm1\}$ is finite.
\end{example}

\section{Hyper-K\"ahler varieties and varieties with \texorpdfstring{$h^{2,0}=1$}{h20=1}}\label{sec:HK}

\subsection{The Beauville--Bogomolov--Fujiki form}
Let $X$ be a projective hyper-K\"ahler variety of dimension $2m$ over $K$, and let $q$ be the Beauville--Bogomolov--Fujiki form on $H^2_\B(X)$ \cite{Be83}. It is a nondegenerate symmetric bilinear form with rational values, and it is a morphism of Hodge structures $H^2\otimes H^2\to\Q(-2)$. It satisfies $q(\sigma,\bar\sigma)>0$ for a symplectic form $\sigma$. Its restriction to $H^{1,1}_\R$ has signature $(1,h^{1,1}-1)$. Fujiki's relation \cite{Fu87} reads
\begin{equation}\label{eq:fujiki}
\tr_\B(u^{2m})=c_X\,q(u)^m\qquad(u\in H^2_\B(X)\otimes\C),
\end{equation}
with a constant $c_X\in\Q_{>0}$. In particular, $(H^2_\B(X),q)$ satisfies the hypotheses of \S\ref{ss:setting}.

\begin{lemma}\label{lem:qdR}
There is a unique symmetric bilinear form $q_\dR$ on $H^2_\dR(X)\otimes_K\Qbar$ such that $q(\Pi x,\Pi y)=(2\pi i)^2q_\dR(x,y)$ for all $x,y\in H^2_\dR(X)\otimes\C$.
\end{lemma}

\begin{proof}
Define a quadratic form on $H^2_\dR\otimes\C$ by $q'(x)=(2\pi i)^{-2}q(\Pi x)$. By (C1), (C4) and \eqref{eq:fujiki},
\[
c_X\,q'(x)^m=(2\pi i)^{-2m}c_Xq(\Pi x)^m=(2\pi i)^{-2m}\tr_\B\bigl(\varpi(x^{2m})\bigr)=\tr_\dR(x^{2m}).
\]
Hence $q'^m=F$, where $F(x)=c_X^{-1}\tr_\dR(x^{2m})$ is a homogeneous polynomial with coefficients in $K$ in the coordinates of $x$. The form $q'$ is nondegenerate in $b_2\ge3$ variables, so it is irreducible over $\C$. Let $F=u\prod_if_i^{a_i}$ be the factorization of $F$ into irreducible polynomials over $\Qbar$, with $u\in\Qbar^\times$. Polynomials irreducible over the algebraically closed field $\Qbar$ remain irreducible over $\C$, and $\C[x]$ is a unique factorization domain. Comparing with $F=q'^m$, there is exactly one $f_i$, and $q'=\kappa f_1$ for some $\kappa\in\C^\times$. Comparing leading coefficients, $\kappa^m\in\Qbar$, so $\kappa\in\Qbar$ and $q'$ has coefficients in $\Qbar$. Let $q_\dR$ be the polarization of $q'$. Uniqueness is clear.
\end{proof}

\subsection{Degree two}
\begin{theorem}[Theorem~E]\label{thm:E}
Let $X$ be a projective hyper-K\"ahler variety over $K$, with $H=H^2(X)$, $T=T(X)$, $E$, $e$, $n$ as in the introduction, and $\Pi$ a period matrix of $H$. Assume that $b_2(X)\ge4$ or that $E=\Q$. Then $Z(\Pi)$ is a torsor under $\MT(H_\B)_{\Qbar}$, smooth and geometrically irreducible, and $\trdeg_\Q\Qbar(\Pi)=1+d(E,n)$. The ideal of relations over $\Qbar$ between $\Pi$ and $2\pi i$ is generated by (R1), (R2) with $\Psi_\B$ and $\Psi_\dR$ the Gram matrices of $q$ and $q_\dR$, (R3) and (R4). The conclusions of Theorem~\ref{thm:C} hold verbatim for the periods of the symplectic form.
\end{theorem}

\begin{proof}
The proofs of Sections~\ref{sec:relations}--\ref{sec:consequences} apply with the following changes. (R1) holds by (C3). (R2) holds by Lemma~\ref{lem:qdR}. For Lemma~\ref{lem:R12}(c), the Gram matrix of $q_\dR$ on $\NS_\dR$ equals that of $q$ on $\NS$, which is nondegenerate by the signature statement above. Proposition~\ref{prop:Edr}, i.e.\ the de Rham--Betti property of the Hodge endomorphisms of $T$, is \cite[\S6]{An96a} (see also \cite[Thm.~6.1]{KSV}) when $b_2\ge4$, and it is vacuous when $E=\Q$. Lemma~\ref{lem:R4} only uses (R2). The Mumford--Tate conjecture in the form of Lemma~\ref{lem:untwist} follows from Theorem~\ref{thm:MTC}, i.e.\ from \cite{An96a} if $b_2\ge4$ and from \cite{IZ26} in general. Lemma~\ref{lem:untwist} was proved for hyper-K\"ahler varieties as well. With these inputs, Proposition~\ref{prop:YX} and Theorems~\ref{thm:B}, \ref{thm:A} and~\ref{thm:C} hold with the same proofs.
\end{proof}

\subsection{All degrees}
\begin{theorem}[Theorem~F]\label{thm:F}
Let $X$ be a projective hyper-K\"ahler variety over $K$, let $H^*=\bigoplus_kH^k(X)$, and let $\Pi$ be a period matrix of $H^*$.
\begin{enumerate}
\item[(1)] $\trdeg_\Q\Qbar(\Pi)\ge\dim\MT(H^*_\B)$.
\item[(2)] Assume that the Andr\'e motive of $X$ is abelian. This is the case if $X$ is of $\mathrm{K3}^{[m]}$, generalized Kummer or $\mathrm{OG6}$ deformation type \cite[Cor.~1.2]{So}, or of $\mathrm{OG10}$ deformation type \cite{FFZ21}. Then $Z(\Pi)=P_{H^*}$, and equality holds in (1).
\item[(3)] Under the assumption of (2), the conclusion of Theorem~\ref{thm:D} holds for all powers $X^r$: every $t\in H^j_\B(X^r)\otimes\Qbar$ with $(2\pi i)^kt\in\varpi_{X^r}(H^j_\dR(X^r)\otimes\Qbar)$ is a $\Qbar$-linear combination of Hodge classes of type $(k,k)$, hence of motivated cycles.
\item[(4)] Under the assumption of (2), the periods of $H^{\mathrm{ev}}(X)$ are algebraic over the field generated by the periods of $H^2(X)$, and $\trdeg_\Q\Qbar(\Pi_{H^{\mathrm{ev}}})=\dim\MT(H^2_\B(X))=1+d(E,n)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Ito and Zou \cite[Thm.~A]{IZ26}, $G_\ell(H^*)^\circ=\MT(H^*_\B)\otimes\Q_\ell$ for all $\ell$. Hence the group $G_{H^*}$ of Theorem~\ref{thm:orbit} is $\MT(H^*_\B)$ by Lemma~\ref{lem:descent}, and Theorem~\ref{thm:orbit}(b) gives the bound.

(2) If the Andr\'e motive of $X$ is abelian, Andr\'e's theorem \cite[Thm.~0.6.2]{An96b} identifies its motivated Galois group with $\MT(H^*_\B)$. Hence every Hodge tensor of $H^*$ is motivated, thus absolutely Hodge and de Rham--Betti, and $H^*$ has property (AH). Theorem~\ref{thm:criterion}, together with the Mumford--Tate conjecture used in (1), gives the claim.

(3) By (2) and Theorem~\ref{thm:criterion}, $Z(\Pi)=\MT(H^*_\B)(\C)\cdot\Pi$. The period isomorphism of $X^r$ in degree $j$ is a polynomial matrix in the entries of $\Pi$, by (C1). The number $2\pi i$ is a linear form in the entries of $\Pi$ with algebraic coefficients, by (R1) applied to an ample line bundle. The proof of Theorem~\ref{thm:D} then applies, with $\MT(X)$ replaced by $\MT(H^*_\B)$ and $\chi$ by the character through which $\MT(H^*_\B)$ acts on $\NS\subset H^2$.

(4) By Floccari \cite[Cor.~3.6]{Fl22}, the projection $\MT\bigl(\bigoplus_kH^{2k}_\B(k)\bigr)\to\MT(H^2_\B(1))$ is an isomorphism. Hence $\bigoplus_kH^{2k}_\B(k)$ lies in the Tannakian category generated by $H^2_\B(1)$. Since $\Q(1)$ lies in the Tannakian category generated by $H^2_\B$ (through $\NS$), $H^{\mathrm{ev}}_\B$ lies in that generated by $H^2_\B$, and $\MT(H^{\mathrm{ev}}_\B)\to\MT(H^2_\B)$ is an isomorphism. By (2) applied to the direct summand $H^{\mathrm{ev}}$ (the argument of (1) and (2) applies to it verbatim), $\trdeg\Qbar(\Pi_{H^{\mathrm{ev}}})=\dim\MT(H^{\mathrm{ev}}_\B)=\dim\MT(H^2_\B)$. By Theorem~\ref{thm:criterion} applied to $H^2$, which has property (AH) and satisfies the Mumford--Tate conjecture by the arguments of (1) and (2), the latter equals $\trdeg\Qbar(\Pi_{H^2})$, and it equals $1+d(E,n)$ by Proposition~\ref{prop:MTH}. Since $\Qbar(\Pi_{H^2})\subset\Qbar(\Pi_{H^{\mathrm{ev}}})$, the larger field is algebraic over the smaller one.
\end{proof}

\subsection{Varieties with \texorpdfstring{$h^{2,0}=1$}{h20=1}}
The method applies to the second cohomology of other varieties with $h^{2,0}=1$, as soon as the Mumford--Tate conjecture is known. We record the case $E=\Q$, where no information on absolute Hodge classes is needed.

\begin{theorem}\label{thm:moonen}
Let $Y$ be a smooth projective variety of dimension $d\ge2$ over $K$ with $h^{2,0}(Y)=1$. Assume that $Y_\C$ is a fibre of a smooth projective family over a smooth connected complex base whose variation of Hodge structure $R^2f_*\Q$ is not isotrivial. Let $\NS\subset H^2_\B(Y)$ be the span of the Chern classes of line bundles on $Y_{\Qbar}$, $\rho=\dim\NS$, $b_2=\dim H^2_\B(Y)$, and let $T$ be the orthogonal complement of $\NS$ for the Lefschetz form $\psi_h(x,y)=\tr_\B(x\cup y\cup h^{d-2})$ attached to an ample class $h$. If $\End_{\mathrm{Hdg}}(T)=\Q$, then the $\Qbar$-Zariski closure of $(\Pi,2\pi i)$, where $\Pi$ is a period matrix of $H^2(Y)$, is the subvariety of $\GL_{b_2}\times\Gm$ cut out by the relations (R1), (R2) for $\psi_h$, and (R4); it is a torsor under $\MT(H^2_\B(Y))_{\Qbar}$, and
\[
\trdeg_\Q\Qbar(\Pi)=1+\tfrac12(b_2-\rho)(b_2-\rho-1).
\]
\end{theorem}

\begin{proof}
By the hard Lefschetz theorem and the Hodge--Riemann bilinear relations, $(H^2_\B(Y),\psi_h)$ satisfies the hypotheses of \S\ref{ss:setting}. Here $T$ lies in the primitive part $h^\perp$, on which $\pm\psi_h$ is a polarization. The relation (R2) for $\psi_h$ reads $\psi_h(\Pi x,\Pi y)=(2\pi i)^2\psi_{h,\dR}(x,y)$, with $\psi_{h,\dR}(x,y)=\tr_\dR(x\cup y\cup c_1^\dR(h)^{d-2})$. It follows from (C1), (C3) and (C4), exactly as in Lemma~\ref{lem:R12}. By Moonen's theorem \cite{Mo17}, the Mumford--Tate conjecture holds for $H^2(Y)$, and Lemma~\ref{lem:untwist} applies with the same proof. Since $E=\Q$, the relation (R3) is empty. The rest of the argument is that of Section~\ref{sec:proofsAB}, with $d(\Q,n)=\tfrac12n(n-1)$ and $n=b_2-\rho$.
\end{proof}

\appendix
\section{Algebraic groups}\label{app:groups}

\begin{lemma}\label{lem:descent}
Let $k\subset k'$ be fields, $V$ a finite-dimensional $k$-vector space, and $G_1,G_2\subset\GL(V)$ closed subschemes with $G_{1,k'}=G_{2,k'}$. Then $G_1=G_2$.
\end{lemma}

\begin{proof}
Let $A=k[\GL(V)]$ and let $I_1,I_2\subset A$ be the ideals of $G_1,G_2$. For a $k$-subspace $W\subset A$ we have $(W\otimes_kk')\cap A=W$: choose a $k$-basis of $A$ extending a basis of $W$; it is also a $k'$-basis of $A\otimes k'$, and an element of $A$ lies in $W\otimes k'$ if and only if its coordinates outside $W$ vanish. Hence $I_1=(I_1\otimes k')\cap A=(I_2\otimes k')\cap A=I_2$.
\end{proof}

\begin{lemma}\label{lem:chevalley}
Let $G\subset\GL(V)$ be a reductive algebraic group over a field $k$ of characteristic zero. Then $G$ is the subgroup of $\GL(V)$ fixing all $G$-invariant elements of $\cT(V)$.
\end{lemma}

\begin{proof}
Let $G'$ be the subgroup fixing all $G$-invariant tensors; clearly $G\subset G'$. By Chevalley's theorem \cite[I, Prop.~3.1(b)]{DMOS}, there are a finite sum $W$ of spaces $\cT^{a,b}(V)$ and a line $L\subset W$ such that $G$ is the stabilizer of $L$. Since $G$ is reductive and $k$ has characteristic zero, representations of $G$ are semisimple. Hence $L^\vee$, a quotient of $W^\vee$, is isomorphic to a $G$-stable line $L'\subset W^\vee$, and $W^\vee$ is again a sum of spaces $\cT^{b,a}(V)$. Let $\ell\in L$ and $\lambda\in L'$ be generators. Then $\ell\otimes\lambda\in W\otimes W^\vee\subset\cT(V)$ is $G$-invariant, since $G$ acts on $L$ and $L'$ by inverse characters. If $g\in G'$, then $g\ell\otimes g\lambda=\ell\otimes\lambda$, which forces $g\ell\in k\ell$, so $g\in G$.
\end{proof}

\begin{lemma}\label{lem:goursat}
Let $F$ be a field of characteristic zero, $B$ a connected reductive group over $F$, and $G\subset\Gm\times B$ a connected closed subgroup whose projections to $\Gm$ and to $B$ are surjective. Then either $G=\Gm\times B$, or there are an integer $k\neq0$ and a nontrivial character $\phi\colon B_{\bar F}\to\Gm$ such that $\phi(b)=\lambda^k$ for all $(\lambda,b)\in G(\bar F)$.
\end{lemma}

\begin{proof}
Let $N=\{b\in B:(1,b)\in G\}$. It is a closed subgroup of $B$, normal because $G$ surjects onto $B$. The kernel of the first projection $p_1\colon G\to\Gm$ is $1\times N$, so $p_1$ induces an isomorphism $G/(1\times N)\cong\Gm$. The second projection induces a surjection $G/(1\times N)\to B/N$. Hence $B/N$ is a connected quotient of $\Gm$, so it is either trivial or a one-dimensional torus. In the first case $N=B$, so $G\supset1\times B$, and since $p_1$ is surjective, $G=\Gm\times B$. In the second case, choose over $\bar F$ an isomorphism $B/N\cong\Gm$ and let $\phi\colon B_{\bar F}\to\Gm$ be the induced nontrivial character. The surjective homomorphism $\Gm\cong G/(1\times N)\to B/N\cong\Gm$ is $\lambda\mapsto\lambda^k$ for some $k\neq0$. For $(\lambda,b)\in G$, the class of $(\lambda,b)$ in $G/(1\times N)$ corresponds to $\lambda$, and its image in $B/N$ is the class of $b$. Hence $\phi(b)=\lambda^k$.
\end{proof}

\begin{lemma}\label{lem:centralizer}
Let $E$ be a totally real or CM field and $T$ a free $E$-module of rank $n$. Let $\psi$ be a nondegenerate symmetric $\Q$-bilinear form on $T$ with $\psi(\alpha x,y)=\psi(x,\alpha^\ast y)$ for $\alpha\in E$, and let $\Phi$ be as in Theorem~\ref{thm:zarhin}(b).
\begin{enumerate}
\item[(a)] For every $\Q$-algebra $A$, an $E\otimes A$-linear automorphism of $T\otimes A$ preserves $\psi$ if and only if it preserves $\Phi$. Hence the centralizer $\Or_E(T)$ of $E$ in $\Or(T,\psi)$ is $\Res_{E/\Q}\Or(T,\Phi)$ in the totally real case and $\Res_{E_0/\Q}\U(T,\Phi)$ in the CM case.
\item[(b)] In the totally real case $\Or_E(T)^\circ=\Res_{E/\Q}\SO(T,\Phi)$. In the CM case $\Or_E(T)$ is connected, and $\U(T,\Phi)\otimes_{E_0,\tau}\C\cong\GL_n$ for every embedding $\tau\colon E_0\to\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The trace form $E\times E\to\Q$ is nondegenerate. Hence $\Phi(x,y)$ is characterized by the identities $\tr_{E/\Q}(\alpha\,\Phi(x,y))=\psi(\alpha x,y)$ for $\alpha\in E$, and the same holds after any base change. If $g$ is $E$-linear and preserves $\psi$, then $\tr(\alpha\Phi(gx,gy))=\psi(\alpha gx,gy)=\psi(g(\alpha x),gy)=\psi(\alpha x,y)=\tr(\alpha\Phi(x,y))$, so $g$ preserves $\Phi$. The converse is clear. (b) Over $\C$, $\Res_{E/\Q}\SO(T,\Phi)\otimes\C=\prod_{\sigma}\SO_n$ is connected, and it is the kernel of the determinants $\det_\sigma$ with values in $\pm1$ on $\Res_{E/\Q}\Or(T,\Phi)$. In the CM case, $E\otimes_{E_0,\tau}\C\cong\C\times\C$, with the involution exchanging the factors. A hermitian form over $\C\times\C$ is a perfect pairing between the two factors $T_\sigma$ and $T_{\bar\sigma}$, and its unitary group is $\{(g,{}^tg^{-1})\}\cong\GL(T_\sigma)$, which is connected.
\end{proof}

\begin{lemma}\label{lem:witt}
Let $(W,\psi)$ be a nondegenerate quadratic space over $\C$ of dimension $n\ge3$. Then $\SO(W,\psi)$ acts transitively on the set of nonzero isotropic vectors.
\end{lemma}

\begin{proof}
Let $v,v'$ be nonzero isotropic vectors. By Witt's theorem there is $g\in\Or(W)$ with $gv=v'$. If $\det g=-1$, choose a non-isotropic vector $u\in v'^\perp$; it exists because $v'^\perp$ has dimension $n-1\ge2$ and is not totally isotropic, since a totally isotropic subspace has dimension $\le n/2$. The reflection $s_u$ fixes $v'$, and $s_ug\in\SO(W)$ maps $v$ to $v'$.
\end{proof}

\end{document}